\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype}
\definecolor{ink}{HTML}{174765}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Y}{Y_n}
\newcommand{\Z}{Z_n}
\newcommand{\Ov}{O_n}

\newcommand{\e}{\mathrm e}

\newcommand{\dd}{\mathrm d}

\newcommand{\PP}{\mathcal P}
\hypersetup{pdftitle={Adaptive sensing and the purchase threshold under minimax regret},pdfauthor={Atsuo Sadahiro}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Adaptive sensing and the purchase threshold\\[4pt] under minimax regret\par}
\medskip
{\large Atsuo Sadahiro}\par
\small ORCID 0009-0007-0245-0426
\end{center}
\begin{abstract}
A predictor can buy $n$ binary measurements of one latent draw. The predictor knows only the mean of its distribution. An oracle knows the distribution and faces the same price and sensing options. One sensor measures squared magnitude, and the other responds linearly to the sign and size of the draw. For sign sensitivity $0<b\le10^{-3}$ we give a computer-assisted proof that, for every integer $n\ge1$, adaptive and fixed sensing have the same maximum oracle gain over priors and the same purchase threshold under minimax regret. We identify the maximizing two-point priors, including ties. For every $0<b<1$ and either menu, majority voting on sign readings minimizes worst-case regret at each prescribed purchase probability. In the weak-signal regime we obtain identical, unique purchase probabilities on a left neighborhood of the threshold and compute their linear decay rates. If in addition $nb^2\le .56$, the optimal purchase probability and minimax regret coincide at every price. For all sensitivities in $(0,1)$ we bound the difference of minimax regrets uniformly in price by a quantity tending to zero. At $nb^2=1$ and $n\ge10^6$ the adaptive purchase probability exceeds the fixed one by at most $1/(3n)$ and cannot be smaller. For each such horizon an interval of prices gives a difference between $n^{-106}$ and $.04/n$. At one million readings this includes every price from $.20702$ to $.20707$. For the uncontracted two-point family, adaptation first helps at three readings. For every $n\ge3$ and every $0<b<1$ we exhibit an interval of priors where it strictly improves on every fixed list. The proof combines a stopping-time representation, signed terminal functions for a fair walk, and a reverse-time bound for a conditioned walk.
\end{abstract}
\section{The decision problem}
Suppose a laboratory must decide whether to buy a measurement package before seeing any outcomes. Once purchased, the package permits $n$ readings. Does the option to choose each sensor after seeing earlier readings raise the price at which the laboratory will buy? Under minimax regret, the benchmark also receives this option. We study the resulting purchase decision in a two-sensor experiment.

Let $X\sim P$ on $[-1,1]$ with known mean zero. Given $X=x$, a target $\Theta$ and fresh binary measurements are independent with success probabilities
\[
 \Prob_x(\Theta=1)=(1+x)/2,\qquad \Prob_x(Y=1)=x^2,\qquad
 \Prob_x(Z=1)=(1+bx)/2,\quad 0<b<1.
\]
A policy predicts $\Theta$ immediately or pays $C>0$ for $n\ge1$ measurements before predicting. Misclassification costs one. A fixed design ($F$) chooses the entire list before observation. An adaptive design ($A$) chooses each type using past outcomes. Both may randomize and use all observations to predict. The oracle knows $P$, has no direct observation of $X$, and has the same menu and price.

For a post-purchase rule with probability $\rho(x)$ of predicting one given $x$, write $R(P)=\E_P[X\rho(X)]$ for its gain over immediate prediction of zero and $\mathcal V(P)=\max_\rho R(P)$. Immediate predictions tie. At purchase probability $\pi $, minimize
\begin{equation}\label{reg}
 \mathcal D(\pi ,\rho)=\sup_{P:\E_P X=0}\big\{[\mathcal V(P)-C]_+-\pi (R(P)-C)\big\}.
\end{equation}
Randomization mixes finitely many pure policies, so optimizers exist. Write $L=\max_P \mathcal V(P)$. Define $G$ as the supremum of prices for which every optimal policy buys with positive probability. We prove the boundary convention as well.

\section{An exact threshold for every horizon}
Let $P_t$ assign masses $1/(1+t),t/(1+t)$ to $t,-1$ for $0\le t\le1$. Let $r_n(x)$ denote the probability that a majority of $n$ readings of $Z$ predicts one, breaking ties fairly. Set
\begin{align*}
 y_n(t)&=\frac{t(1-t^{2n})}{1+t},&
 a_n^{2n}(2n+1+2na_n)&=1,\quad a_n\in(0,1),\\
 g_n(t)&=\frac{t}{1+t}\{r_n(t)-r_n(-1)\},&
 \Y&=y_n(a_n),\qquad \Z(b)=g_n(1).
\end{align*}
The functions $r_n,g_n$ depend on $b$. Differentiation gives $a_n$ as the unique maximizer of $y_n$. Define $\beta_n$ by $\Z(\beta_n)=\Y$, uniquely since $\Z$ increases strictly from zero to $1/2$.

\begin{thm}\label{main}
For every $0<b\le 10^{-3}$ and every integer $n\ge1$,
\[
 L_F=L_A=\max\{\Y,\Z(b)\},\qquad
 G_F=G_A=\begin{cases}
 g_n(a_n)&b\le\beta_n,\\
 \Z(b)&b>\beta_n .
 \end{cases}
\]
In both menus all optimal purchase probabilities are positive for $C<G$ and zero for $C\ge G$. The same conclusions hold for arbitrary sets of admissible deterministic trees between $F$ and $A$, with private mixtures allowed. The maximizing parameters of $\mathcal V(P_t)$ are exactly $a_n$ if $b<\beta_n$, exactly $1$ if $b>\beta_n$, and both at equality.
\end{thm}

Section~\ref{localprice} strengthens this price comparison. For each fixed $(n,b)$ in Theorem~\ref{main}, the optimal purchase probabilities coincide throughout a left neighborhood of $G$, even if the values of individual experiments differ. Section~\ref{globalprice} gives a sufficient condition for equality at all prices. Theorem~\ref{strictdemand} shows that a common purchase threshold can coexist with different purchase probabilities at lower prices.

\subsection{Exactly when adaptation can help at a two-point prior}

The maximum over priors in Theorem~\ref{main} is essential. The next result concerns the original sensors and needs no computer-assisted estimates.

\begin{thm}\label{localgap}
Fix $0<b<1$. For $n=1,2$, $\mathcal V_A(P_t)=\mathcal V_F(P_t)$ for every $t\in[0,1]$.
For every $n\ge3$ define
\[
 \varepsilon_n(b)=\frac{b-b^3}{4(n-1)+3b}.
\]
If $0<1-t<\varepsilon_n(b)$, every optimal fixed list uses $k\ge3$ signs. For each such list, putting $p=(1+bt)/2$, we have
\[
 \mathcal V_A(P_t)-\mathcal V_F(P_t)\ \ge\
 \frac{t}{1+t}(1-p)^{k-1}t^{2(n-k)}(1-t^2)>0 .
\]
\end{thm}
\begin{proof}
At $t=0$ all gains vanish. For $t>0$, divide gains by $t/(1+t)$. Conditional leaf probabilities under the two atoms now have equal weights, so the optimal normalized gain is the sum of positive likelihood differences, equivalently total variation. A failed $Y$ certifies the positive atom. Write $q=(1-b)/2$. We have
\[
 p(1-p)-q(1-q)=b^2(1-t^2)/4\ge0 .
\]

One reading leaves no decision about the next sensor. With two readings, if $Y$ comes first, only its success branch matters for the next choice. A fixed second sensor therefore suffices. If $Z$ comes first and is one, both continuations with another $Z$ have nonnegative likelihood difference, by the displayed identity and $p>q$. Ignoring a second reading and predicting one achieves the same contribution $p-q$. After a zero, a second $Z$ contributes only $b^2(1-t^2)/4$, while a $Y$ contributes $(1-p)(1-t^2)$ on failure alone. If $1-p\ge b^2/4$, the list $ZY$ is therefore optimal among trees starting with $Z$. Otherwise $bt>1-b^2/2>1/2$. Then $b>1/2$ and $t>1/(2b)$, so $t^2p>3/(16b^2)>q$ since $b^2(1-b)\le4/27$. In this case $Y$ after a one adds nothing to predicting one, and $ZZ$ attains the optimum among trees starting with $Z$. Randomization cannot increase the best gain.

Now put $e=1-t$ with $0<e<\varepsilon_n(b)$ and $n\ge3$. For $k=1,2$ signs the normalized sign-only gain is at most $b$. Indeed the pair of sign success probabilities $p,q$ is obtained from $1-q,q$ by retaining a sign with probability $(1+t)/2$ and otherwise drawing from the negative law. With one or two symmetric signs the total variation is $b$. Adding $n-k$ magnitudes increases this by at most $1-t^{2(n-k)}\le 2(n-k)e$ by coupling their positive outcomes to all successes. With no signs the gain is at most $2ne<b$. Thus every fixed list with at most two signs has normalized gain at most $b+2(n-1)e$.

Three signs with majority, ignoring any remaining readings, have normalized gain
\[
 \frac{3bt-b^3t^3+3b-b^3}{4}
 \ge b+\frac{b-b^3}{2}-\frac{3be}{4}
 > b+2(n-1)e .
\]
The last strict inequality follows even with $3be/2$ in place of $3be/4$. Hence any maximizing fixed list has $k\ge3$.

Reorder this list to put its signs first. After $k-1$ zeros, a positive last sign followed by all magnitude successes still favors the negative atom. Indeed $t>b$ since $\varepsilon_n(b)<1-b$, and the likelihood ratio is bounded by
\[
 \frac{p}{q}\left(\frac{1-p}{1-q}\right)^{k-1}
 \le \frac{(1-bt)^2}{1-b^2}<1 .
\]
A negative last sign gives an even smaller ratio. On this prefix replace the last sign by one more magnitude reading. Predict one on any magnitude failure and zero otherwise. Elsewhere retain the optimal fixed rule. The new positive decision has additional mass $(1-p)^{k-1}t^{2(n-k)}(1-t^2)$ under the positive atom and zero under the negative one. Restoring the gain factor proves the bound.
\end{proof}

The interval is sufficient and need not be maximal. Its width decreases with $n$. For a fixed sensitivity in Theorem~\ref{main}, the strict pointwise improvement and the equality of purchase thresholds thus coexist at every horizon from three onward.

\paragraph{A numerical instance.}
Take $n=3$, $b=1/1000$, $t=9999/10000$, $p=(1+bt)/2$ and $q=(1-b)/2$. A fixed list with $k$ signs has optimal gain
\[
 \frac t{1+t}\left[1-\sum_{j=0}^k {k\choose j}
 \min\{t^{2(3-k)}p^j(1-p)^{k-j},q^j(1-q)^{k-j}\}\right].
\]
A failed magnitude reading identifies the positive atom. Otherwise, summing the smaller of the two likelihoods gives the formula. For $k=0,1,2,3$, multiplying by $10^9$ and taking floors gives respectively
$299910,599830,574892,749924$ (exact arithmetic in \texttt{example.py}).
Three signs use majority since $p(1-p)^2<q(1-q)^2$ and $p^2(1-p)>q^2(1-q)$.
Now observe two signs. After two zeros use a magnitude reading and predict one precisely on failure. Otherwise use a third sign and majority. The gain over the best fixed list is
$t(1-p)^2(1-t^2)/(1+t)>0$.
Here $1-t=10^{-4}<\varepsilon_3(b)$, so this is also an instance of Theorem~\ref{localgap}.

\subsection{Relation to previous work}
Hayashi~\cite{hay} studies error exponents in binary channel discrimination. In fixed-sample binary controlled sensing, Nitinawarat, Atia and Veeravalli~\cite{nav} identify an asymptotically optimal stationary control for the maximal-error exponent. Harrow et al.~\cite[Sec.~5]{hh} give finite classical examples in which adaptation helps. Theorem~\ref{localgap} locates the first such horizon for the family $P_t$ in this particular experiment. Theorem~\ref{main} compares exact optimized gains and prices at each finite horizon, including ties.

Sadler~\cite{sad} asks when an agent using minimax regret will pay for information. The related paired experiment~\cite{paired} uses the same reflected-prior pricing argument. There the budget counts pairs and purchase activity is studied as the known mean tends to zero. Here the mean is zero throughout and each reading consumes one unit. Choosing a magnitude reading forgoes a sign reading. The new comparison has to control every adaptive allocation of that common budget. The spectral testing problem in~\cite{spectral} instead compares rescheduling opportunities under separate error constraints. Its cost bounds are not used here. We make no claim that $10^{-3}$ is the largest possible sensitivity.

\section{Reduction to two atoms and a stopping problem}
\paragraph{Extremal priors.} For any fixed pair of pure policies the difference in expected loss is affine in $P$. A supporting line to the upper convex hull of the conditional loss difference at mean zero gives at most two contact points bracketing zero that suffice for the maximum (a single point suffices at zero). Thus two atoms suffice in \eqref{reg}, also for mixed predictor policies, by first fixing the oracle action and then maximizing over it. The same applies to $\mathcal V$.

For fixed predictor and oracle actions the conditional loss difference is continuous, as each tree has finitely many leaves and polynomial likelihoods. The supremum over priors commutes with the finite maximum over pure oracle actions, including immediate prediction. The two-point class is compact when we include the degenerate law at zero.

Every nondegenerate mean-zero two-point law is a contraction of $P_t$ or its reflection. To simulate contraction by $d\in[0,1]$, keep each $Y$ success with probability $d^2$ and flip each $Z$ independently with probability $(1-d)/2$. This works at each history and scales the gain by $d$. Hence contracted optimal gain is at most $d$ times the original. Reflection flips the sign readings and the prediction. Consequently only uncontracted laws can maximize a positive gain within the two-point class. We use this argument for the two extreme menus. Any intermediate menu is bounded above by $A$ and retains all the fixed attainers, including the reflected ones.

Write $H$ for the minimum overlap, the sum over leaves of the smaller of the two atom probabilities. At $P_t$ the equal gain weights give $\mathcal V(P_t)=t(1-H)/(1+t)$. For example, a leaf with conditional probabilities $u,v$ under $t,-1$ contributes $t(u-v)/(1+t)$ if we predict one there. Summing the positive parts gives the formula. All $Y$ gives $y_n(t)$, since a failure certifies the positive atom. At $t=1$ the magnitude sensor is constant and all $Z$ gives $\Z$. To upper-bound adaptive performance, strengthen the positive sign probability to $(1+b)/2$ while keeping the negative probability $(1-b)/2$. Keep the stronger outcome with probability $(1+t)/2$ and otherwise sample from the negative law to recover the original sensor.

\paragraph{Deferring magnitude readings.}
For a fixed deterministic adaptive tree, simulate its decisions, supplying a virtual success each time it requests $Y$ and actually observing each requested $Z$. The simulation ends at a virtual leaf. Whether it requests another sign is determined by the signs already seen, since one can run through the intervening virtual successes without any further data. Thus the number $k$ of signs is a stopping time, possibly zero. Now make $m=n-k$ actual magnitude readings. In either tree a magnitude failure has zero likelihood under the atom $-1$, so all leaves containing one contribute zero overlap. For each stopped sign string the all-success leaf has the same two likelihoods in the two trees: the products of the sign likelihoods multiplied by $t^{2m}$ and $1$, respectively. This gives a bijection on all-success leaves, even if the original tree makes further decisions after a failure.

Conversely, any such sign stopping rule followed by the remaining magnitude readings is adaptive. Hence the minimum overlap agrees exactly with the stopping minimum for either sign channel. For fixed lists this argument uses only deterministic counts $k$. The one-sided comparison enters when the positive sign channel is strengthened. From now on $H$ denotes the minimum overlap in the strengthened adaptive experiment, so the original gain is at most $t(1-H)/(1+t)$.

Let $S_k$ be a fair simple random walk starting at zero. Use
\[
 \lambda=\operatorname{atanh}b,\quad h=\log\cosh\lambda,\quad
 \Delta=\lambda^2,\quad c=-2\log t,\quad c_a=-2\log a_n.
\]
For each fixed prefix the two sign densities relative to the fair walk are $\exp(\pm\lambda S_k-kh)$. Thus with $x=\lambda S_k$,
\begin{equation}\label{stop}
 H=\inf_k\E\big[\e^{-kh}\min\{\e^{x-cm},\e^{-x}\}\big],\qquad
 \Ov=1-2\Z=\e^{-nh}\E\e^{-|\lambda S_n|}.
\end{equation}
Here $m=n-k$ and the infimum ranges over stopping times of the sign filtration. We henceforth take $0<t<1$ unless specified. At $t=0$ the gain is zero. Put
\[
 u=\log(.001/b),\quad v=nb^2,\quad V=n\Delta,\quad W=v+\log v-4u,\quad r=c/\Delta .
\]
Here $V$ denotes scaled time, $\mathcal V(P)$ denotes gain, $T$ is remaining scaled time and $r$ is a scalar. Write $T=m\Delta$, $q=m/n$, $\ell=1.5\log v$, $O=\Ov$, $U=1-2\Y$, and $H_*=e^{nh+\ell}H$. The two stopping costs after scaling by $e^{nh}$ are
\begin{equation}\label{cost}
 e^{x+(nh-nc)q},\qquad e^{mh-x}.
\end{equation}
We have $\lambda<.00101$, $v\le V\le1.00001v$. When $W\le31.41$ and $v\ge17$, $v\le31.41+4u$, so $v\lambda<.034$ and $v/2\le nh\le v/2+.00002$ by $h=-\log(1-b^2)/2$.

\begin{center}
\begin{tabular}{lll}
\toprule
Region & Conclusion for $0<t<1$ & Proof\\\midrule
$W\le26.89$ & Only $a_n$ can attain $\Y$ or better & \S\ref{left}\\
$W>26.89,\ r\le.43$ & Strictly below the larger gain & \S\ref{reverse}\\
$W\ge31.41$ & Strictly below $\Z$ & \S\ref{reverse}\\
$26.89<W<31.41,\ r>.43$ & Only $a_n$ can attain the maximum & \S\ref{middle}\\
\bottomrule
\end{tabular}
\end{center}
In the first row the proof includes $t=1$ and gives strict inequality there. The last row lists a candidate, which attains the maximum only if $\Y\ge\Z$.

\section{Comparison functions for the fair walk}\label{kernel}
Let $p_m(i)=\Prob(S_m=i)$ and let $P$ average over the two neighboring points on $\lambda\mathbb Z$. A conditional terminal expectation $P^m f(y+x)$ is a martingale in $k$. If it lies below both costs in \eqref{cost}, its initial value bounds $e^{nh}H$ from below. Signs of the terminal values are unrestricted since stopping is bounded.

\paragraph{Lattice estimates.}
For $m\ge1000$ the central mass is between $.797/\sqrt m$ and $.8/\sqrt m$. For even $m$, multiplying by $\sqrt m$ and $\sqrt{m+1}$ gives respectively increasing and decreasing sequences by the two-step ratio. For odd $m$ use the next even mass and monotonicity of the lower product within each parity. Direct checks start at 1000 and 1001. On the accessible parity the log ratio from $i$ to $i+2$ is $-2\operatorname{atanh}((i+1)/(m+1))$. Thus the ratio to the central mass is at most $e^{(1-i^2)/(2(m+1))}$ and at least $1-i^2/(2m)$, the latter by multiplying $1-2(j+1)/(m+j+2)$ from the center out. All mass functions vanish off their support.

For $1\le d\le1.8$ let $f_d(z)=\min(z,e^{2d-1-z})$ on $z\ge0$, extended oddly. Choose $l$ at least the intersection of the two branches and
\[
 B>.8\{l^3/3+l(l+1)+4(.00101)l^2\}.
\]
Use $l=1,B=1.91$ when $d=1$. Define
\[
 B_m=P^mf_d,\quad N_m=(B_m+B_{m+1})/(1+\cosh\lambda),\quad
 M_m=\max_{y\in\lambda\mathbb Z}e^{-y}N_m(y).
\]
\begin{lem}\label{odd}
For $v\ge17$, $W\le31.41$, a maximizing $y_0$ satisfies $y_0\ge1-1.2/v$. At all times
\[
 eM_m\le\min(1,.81l/\sqrt T,B/T^{3/2}),\qquad
 M_m/M_{m+1}\le (m+4)/(m+1).
\]
At zero time use only the constant bound. If $y$ is the first lattice point at least $\max(d,y_0)$ of the same parity as $y_0$ in lattice units, then
\[
 e^{-y}N_n(y)\ge R_d(v)M_n,\qquad
 R_d(v)=(d+.003)\exp\{1-d-.003-.501[(d+.003)^2-(1-1.2/v)^2]/v\}.
\]
\end{lem}
\begin{proof}
On positive lattice indices the absorbed kernel is
$A_m(i,j)=p_m(j-i)-p_m(j+i)$. Reflection gives nonnegativity. Replacing $f_d$ there by $z$ gives the first bound. Replacing it by $\min(z,l)$ and extending oddly gives a convolution whose slope is at most the mass in an interval of length $2l$, at most $.8(l+\lambda)/\sqrt T$. Time-dependent bounds are needed only for $m\ge1000$.
For the third bound telescope
\[
 D_m(s)=p_m(s)-p_m(s+2)=\frac{2(s+1)p_m(s)}{m+s+2}
\]
from $|i-j|$ to $i+j-2$ in steps of two. The sum of $s+1$ is $ij$, so $A_m(i,j)\le1.6ij/m^{3/2}$. The integral of $zf_d(z)$ is bounded by $l^3/3+l(l+1)$ and its total variation by $2l^2$. The accessible mesh has spacing $2\lambda$, giving the stated $B$. Use $ye^{1-y}\le1$. Also
$D_{m+2}(s)/D_m(s)=(m+2)(m+1)/[(m+3)^2-(s+1)^2]\ge(m+1)/(m+4)$
where the denominator mass is positive. Add the common $B_{m+1}$ term on the positive half-line to obtain the time ratio.

For starts $i,i+2$ the ratio of the second row of $A_m$ to the first is increasing along accessible endpoints. Swapping tails at the first meeting injects oppositely ordered path pairs into ordered pairs, proving the cross-product inequality even at zeros. The first endpoint has index 1 or 2, with masses $2ip_{m+1}(i)/(m+1)$ or $4ip_{m+2}(i)/(m+2)$. Thus for $m=n,n+1$ and $i\lambda\le d+.003$ in the cases used below ($d\le1.8$), the ratio is at least
$(i+2)(n+1-i)/(i(n+3+i))$.
For $z=i\lambda<1-1.2/v$ the log increment after weighting by $e^{-z}$, divided by $2\lambda$, is at least
$1/(z+\lambda)-1-1.001/v>0$, using $v\lambda<.034$.
When moving the maximizer, the sum of $2\operatorname{atanh}((i+1)/(n+2))$ is at most $.501(y^2-y_0^2)/v$ by telescoping squares. Now $d\le y<d+.003$ if moved, and $y_0e^{1-y_0}\le1$. This proves the claim.
\end{proof}

\paragraph{Time comparison.}
For $0<q_0<1$, let $D$ be a budget satisfying $D>-3\log(q_0)/(1-q_0)$. Write $t_0=(.81l)^2$, $t_1=B/(.81l)$ with $t_0<t_1<q_0 V$. If
\begin{equation}\label{times}
 eM_n e^D>\max\{e^{t_0D/V},\ .81l e^{t_1D/V}/\sqrt{t_1},\
 B e^{q_0D}/(q_0V)^{3/2}\},
\end{equation}
then $M_m/M_n\le e^{D(1-q)}$. For $q\ge q_0$ sum the log ratios to get $3\log(1/q)$ and use the chord to $q=1$. For smaller $q$ apply log convexity to each successive upper bound for $eM_m e^{Dq}$, splitting at $t_0,t_1$.

\begin{lem}\label{common}
For $v\ge17$ and $W\le31.41$ put $D=\ell+\log[(.5+(\ell+.45)/v)/.896]$. Then $H\ge\min(e^{-nc},e^{-nh-D})$.
\end{lem}
\begin{proof}
Use $d=1$. We first show $eM_n v^{3/2}\ge1.85(1-4.1/v)$. Choose $|y-1|\le\lambda$. For $m=n,n+1$ on the correct parity the central lower estimate gives
\[
 D_m(s)\ge 2(.797)(s+1)m^{-3/2}\{1-[(s+1)^2+3]/(2m)\}.
\]
The sum of $(s+1)^3$ in the preceding telescoping argument is $ij(i^2+j^2-1)$. Put $J_a=\lambda\sum_{j\ge1}(j\lambda)^a f_1(j\lambda)$. Integration and the variation bound give $|J_1-7/3|\le2\lambda$, $|J_3-16.2|\le8\lambda$. Combining the two parities gives a relative loss of at most $(y^2+J_3/J_1+2\Delta)/(2v)<4.1/v$. The leading factor is at least
$.797J_1ye^{1-y}[2/(1+\cosh\lambda)](v/(V+\Delta))^{3/2}>1.85$.

We have $4.1<D<\ell$ and
\[
 e^{D+1}M_n>e^{1.005\log v/v}\ge\max(e^{.67D/v},e^{2.4/v}).
\]
Indeed $1.85(1-4.1/v)(.5+(\ell+.45)/v)(1-1.005\log v/v)>.896$.
The last two factors together increase as their log variable ranges from $2.833$ to $\log v$, since $1.5-.5025-1.005(3\log v+.45)/v>0$. Insert $2.833$ and use log concavity in $1/v$ at 0 and $1/17$.
Take $q_0=.55$. For the small-time part of the time comparison use the successive bounds $1,.813/\sqrt T,1.91/T^{3/2}$ with breaks $.67,2.4$. At $.67$ use $.813^2<.67$, at $2.4$ use $D/v<.251$, and at $.55V$ use $1.91(.55)^{-3/2}v^{-.675}<1$. This gives the same time ratio.
Thus $N_m(y_0+x)/N_n(y_0)$ is initially one and bounded by $e^{x+D(1-q)}$. It is also bounded by $e^{D+mh-x}$ since $N_m(z)\le e^{1-z+mh}$ and $2(1-y_0)\le2.4/v$. Multiplying by $\min(e^{nh-nc},e^{-D})$ bounds it by both costs in \eqref{cost}. Optional stopping proves the result.
\end{proof}

\subsection{Tilting the negative endpoints}\label{tilt}
For $\delta\ge0$ define $F(z)=f_d(z)$ and $F(-z)=-e^{-2\delta z}f_d(z)$ for $z\ge0$. Put $d'=\lambda\lceil d/\lambda\rceil$, $\zeta =y+\delta T$, $\epsilon=\delta\Delta$. Then
\begin{equation}\label{tiltbound}
 P^mF(y)\le(\zeta +\epsilon)_+\min(1,.813l/\sqrt T,B/T^{3/2}).
\end{equation}
For $i=y/\lambda\ge0$ the odd part is bounded as in Lemma~\ref{odd} by $y$ times the minimum. The remaining term is at most
$2\delta\sum_{j>0}z f_d(z)p_m(j+i)$ with $z=j\lambda$. Using $f_d(z)\le z,l$ in turn and shifting indices gives $\delta T$ and $\delta l\lambda\E|S_m|$. The latter expectation equals $m p_m(0)$ for even $m$ and $m p_{m-1}(0)$ for odd $m$. The long-time estimate is $B\delta/\sqrt T$ by the same integral bound. For $i=-I<0$, the adjacent ratios give $p_m(j-I)/p_m(j+I)\ge e^{2Ij/(m+1)}$. The positive contribution is bounded by the remaining-term estimate with $i$ replaced by $I$ and $\delta$ replaced by $(\delta-I/((m+1)\lambda))_+$. A zero denominator gives no positive contribution. The modified coefficient times $T$ equals $m(\zeta +\epsilon)_+/(m+1)$. Time zero follows directly.

Choose $\Gamma $ with $\delta=(nh+\Gamma -nc)/V\in[0,.8]$. The martingale $\kappa  e^{1-d}P^mF(d'+x)$, $0<\kappa \le1$, is bounded by the second cost since $F(z)\le e^{2d-1-z}$. With $y=d'+x$ the first cost equals $e^{\zeta -d'-\Gamma q}$. For $\zeta +\epsilon>0$ use $(\zeta +\epsilon)e^{-\zeta }\le e^{\epsilon-1}$, and otherwise the comparison is immediate. The ratio is bounded by $\kappa  e^{.002+\Gamma q}$ times the minimum in \eqref{tiltbound}, since $d'-d+\epsilon<.002$. When this ratio is at most one, stopping gives
\begin{equation}\label{init}
 H_*\ge \kappa  e^{1-d} v^{3/2}P^n F(d').
\end{equation}

\paragraph{Initial mass.}
At a positive endpoint $z=j\lambda$ the paired coefficient for start $i=p'/\lambda$, $p'=\lambda\lceil p/\lambda\rceil$, $p=1$ or $d$, is at least
\begin{equation}\label{pair}
 p_m(j-i)(1-e^{-1.999wz}),\qquad w=(\delta V+p)/v,\qquad m=n,n+1 .
\end{equation}
Indeed the reverse ratio is at most $e^{-2ij/(m+1)}$ and $2(\delta+p/(V+2\Delta))\ge1.999w$. For accessible points $0<z\le12.002$ the mass is at least $.797m^{-1/2}e^{-(z-p')^2/(1.999v)}$, by summing adjacent log ratios using $\operatorname{atanh}x\le x/(1-.001^2)$ for the arguments involved.

\section{The magnitude region}\label{left}
Assume $W\le26.89$. The comparison point $t=(4n)^{-1/(2n)}$ gives $U\le(\log(4n)+1)/(4n)$ using $\tanh z\le z$.
For $v\le17$ put $\rho=-\log\cos(\omega\lambda)$, $d=\arctan(\omega)/\omega$,
$D_s=2\arctan(1/\omega)/\omega$, $B_s=n(h+\rho)+D_s$. Use
$f(x)=\sin(\omega(x+d))/\sin(\omega d)$ on $[-d,\pi/\omega-d]$ and zero elsewhere. Since $\omega\lambda<\pi/2$, truncation gives $Pf\ge e^{-\rho}f$. Differentiation gives $f(x)\le\min(e^x,e^{D_s-x})$.
The submartingale $e^{-\max(nc,B_s)+\rho k}f(x)$ is below both unscaled costs by checking the exponents at $k=0,n$. Hence $H\ge\min(e^{-nc},e^{-B_s})$.
We have $B_s<\log(4n/(\log(4n)+2))$. For $n\le1000$ use $\omega=4$, $B_s<.134$. Otherwise use $\omega=.56$, $B_s<3.79+.657v$, and concavity of the right side in $n$ at $1000$ and $17/b^2$ where it exceeds 5 and 15.03 respectively. These bounds follow from $\cos z\ge1-z^2/2$, $\lambda\le b/(1-10^{-6})$ and the alternating series for $\arctan(.56)$. Thus the second bound forces gain strictly below $\Y$ and the first gives at most $y_n(t)$.

For $v>17$ set $D_1=\ell+1.75$, $s=nh+D_1-nc$. Since $a_n\ge1-\log(4n+1)/(2n)>.995$,
\[
 \eta=nc_a-nh-D_1\ge\log(3.99\cdot10^6)-W/2-.00002-1.75>0.
\]
For $s\le0$ Lemma~\ref{common} gives $H\ge e^{-nc}$. Otherwise gain at least $\Y$ requires
\begin{equation}\label{goal}
 e^{nc_a}H\le e^{nc_a}[1-\Y(1+1/t)]
 =1+2n(1-e^{-(s+\eta)/(2n)})\le1+s+\eta .
\end{equation}
Here $\Y e^{nc_a}/a_n=2n$. Thus $e^{1.75}H_*\le1+s$. For $0<s\le4$ this contradicts Lemma~\ref{common}, since both $e^s$ and $e^{1.75}$ exceed $1+s$.

For $s>4$ apply \S\ref{tilt} with $\Gamma =\ell-.5$, $d=l=1$, $B=1.91$, $\kappa =.75$. Then $w=(s-1.25)/v<.8$ and $\delta V=s-2.25>0$. The comparison holds by splitting at $.67,2.4$ as before. At the first break $\kappa e^{.002+.67(.251)}<1$ and at $V$ the bound is $1.91\kappa e^{.002-.5}<1$.
For $a=0,.25,\ldots,5.75$ let $b_a=a+.25$, $M_a=\max(|a-1|,|b_a-1|)+.00101$. Each half-open interval contains at least $.2479/(2\lambda)$ accessible points. By \eqref{pair} and decrease of $(1-e^{-cw})/w$ for $c>0$,
\[
 \frac{\sqrt v P^nF(d')}{w}\ge
 \frac{.398(.2479)}{.8}\sum_a\min(a,e^{1-b_a})e^{-M_a^2/33.98}(1-e^{-1.59a})>.47 .
\]
The rational check gives a lower bound of $.47542106$. From \eqref{init},
$e^{1.75}H_* /(1+s)>.75 e^{1.75}(.47)(2.75/5)>1$.
This also excludes $t=1$ and leaves precisely the maximizer $a_n$.

\section{The sign region and the reverse walk}\label{reverse}
Assume $W>26.89$, so $v>23$. Weight the fair walk by $e^{-|\lambda S_n|}$ and normalize to a probability $Q$. Write $X_m=\lambda S_{n-m}$, $T_m=m\Delta$. At a prefix $x$ the overlap from continuing with signs, divided by the positive prefix probability, is
\[
 f_m(x)=e^{-x-mh}\E e^{-|x+\lambda S_m|}\le\min(1,e^{-2x})
\]
using a fresh walk. Switching to magnitudes gives $\min(e^{-rT_m},e^{-2x})$ in the same units. Their switch-to-continuation ratio is at least $e^{-J}$ where $J=\max_m[rT_m+\log f_m(X_m)]_+$. To see how this pathwise comparison enters the overlap, let $C_k$ be a stopping prefix and $Z_*=\E e^{-|\lambda S_n|}$. Its continuation overlap is
\[
 2^{-k}e^{x-kh} f_m(x)=e^{-nh}Z_* Q(C_k)=O Q(C_k).
\]
The ratio of the switching overlap to this quantity is at least $e^{-J}$ on every extension of $C_k$, since $f_m(x)\le e^{-2x}$. Summing over the disjoint prefixes and taking the infimum gives $H/O\ge\E_Q e^{-J}$. Integrate $1-e^{-J}$ in layers to obtain
\begin{equation}\label{integral}
 (1-H/O)/r\le\int_0^\infty e^{-rz}Q(J>rz)\,\dd z .
\end{equation}

\subsection{A boundary and a reverse-time inequality}
Fix $.4\le w\le1$, $p=1-w/2-.00001$, $d_r=p-r/w$. Tilt the fresh walk by $(1-w)\lambda$. At $y=x+\lambda S_m$, put $A(y)=\max(-wy,(2-w)y)$. Then
\[
 f_m(x)=e^{-wx}\big[\cosh((1-w)\lambda)/\cosh\lambda\big]^m\E_{1-w}e^{-A(y)} .
\]
The bracket to power $m$ is at most $e^{-wpT_m}$ by integrating $\tanh t\ge t-t^3/3$.
The tilted mass is at most $.801/\sqrt m$ for $m\ge1000$. Indeed the tilted increment variance is $\sigma^2\ge.999998$. Fourier inversion bounds the mass by
\[
 \frac2\pi\int_0^{\pi/2}e^{-m\sigma^2\sin^2 t/2}\,\dd t
 \le\sqrt{2/(\pi m\sigma^2)}(1+1/(m\sigma^2))+e^{-m\sigma^2/8}
\]
by using the Jacobian bound $1+y^2$ for $y=\sin t\le1/2$.
Put $L=w(2-w)\sqrt T/.801$. The interval $A\le s$ gives probability at most $.801/\sqrt m+s/L$ for $s\ge0$. Hence $A$ stochastically dominates a uniform variable on $[0,L]$ minus $.801L/\sqrt m\le2w\lambda$. For $z\ge.0016$, $J>rz$ therefore implies, for some $T_m>z$,
\begin{equation}\label{hit}
 -X_m>d_r T_m+rz/w+g(T_m),\quad
 g(T)=w^{-1}\log[L/(1-e^{-L})]-.00202 .
\end{equation}
The function $g$ is increasing and concave by differentiation. For $z<V$ lower the boundary to its chord $B-D(V-T)$, with values $P=pz+g(z)$ and $B=d_rV+rz/w+g(V)$ at $z,V$. The choices below have $-.2\le d_r\le1$ and $|D|\le2$ since the added slope is at most $(2-w)/(.801\sqrt V)$. For $z\ge V$ the event is empty.

The following argument works for any such affine lower boundary with $B\ge.007$ and $|D|\le2$. Put $L_*=B/\lambda$, $\eta_*=.502$, $L_0=L_*-\eta_*$, $q_k=1/(k-1/2)$ and $\mathcal F_k=\sigma(S_k,\ldots,S_n)$. Given $\mathcal F_k$ with $S_k=i$, all prefixes ending at $i$ have equal weight because the terminal weight is fixed. By counting up-steps,
$Q(S_{k-1}=i-1\mid\mathcal F_k)=(1+i/k)/2$.
For $k\ge2$ the conditional mean of $S_{k-1}/(k-1)$ is $i/k$ and its range has width at most $2/(k-1)$. The second derivative of the conditional log moment generating function is a tilted variance bounded by one fourth the squared width. Integrating twice and using
\[
 q_{k-1}-q_k=\frac1{(k-1)^2-1/4}\ge\frac1{(k-1)^2}
\]
gives $\E_Q[R_{k-1}\mid\mathcal F_k]\le R_k$ for
$R_k=\exp(-2L_0 S_k/k-2L_0^2 q_k)$.

A chord hit means $S_k\le-L_*+D\lambda k$. It requires $k\ge L_* /(1+2\lambda)>6$, so in particular $k=0$ is excluded. At a hit $L_*/(2k)\le(1+2\lambda)/2<\eta_*$, whence $L_0 q_k\le L_*/k$ and $R_k\ge e^{-2L_0D\lambda}$. Start at $K=n-j$ with $T_j\le z<V$. Stop at the first chord hit as $k$ decreases from $K$ to 1, or at 1 if none occurs. Every crossing in \eqref{hit} entails such a hit. Bounded stopping conditional on $\mathcal F_K$ gives a hit probability at most $\min(1,R_K e^{2L_0D\lambda})$. Using $q_K\ge1/K$ yields the upper bound
\begin{equation}\label{bridge}
 h_\theta(-X_j-B+D(V-T_j)+\eta_*\lambda),\qquad
 h_\theta(x)=\min(1,e^{\theta x}),\quad\theta=2(B-\eta_*\lambda)/(V-T_j).
\end{equation}

\subsection{Bounds used in the quadrature}
On each integration cell $[z_0,z_1]$ replace $J>rz$ by $J>rz_0$ before fixing $j=\lfloor z_0/\Delta\rfloor$. Now $B-D(V-T_j)\ge P-2\Delta$, with $P$ evaluated at $z_0$. For $r_0<r\le R$, $a\le V\le A_0$, $z_1<a$, take $d\le p-R/w$. A positive value of
\[
 h_*=\frac{dA_0+g(A_0)+r_0z_0/w-.007}{\max(1,A_0-z_0+.0000011)}
\]
ensures $B\ge.007$ and $\theta\ge2h_*$. Indeed $(g(V)+r_0 z_0/w-.007)/V$ decreases since $Vg'(V)\le1/(2w)$ and $w(g(V)-.007)>1/2$ for $V\ge23$. The upper bound $1-(z_0-.0000011)/V$ on the denominator divided by $V$ increases. For $A_0=\infty$ use $h_*=d$. Use probability one for nonpositive bounds or $z_1\ge a$.

Use a reference law with endpoint mass $\mu(i)=e^{-|\lambda i|}/M$ on the parity of $n$ and independent fair reverse steps. A specified endpoint $i$ and $j$ final increments have reference probability $e^{-|\lambda i|}2^{-j}/M$. Under $Q$ their probability is $e^{-|\lambda i|}2^{-j}p_{n-j}(S_{n-j})/Z_*$, including zero for an infeasible prefix. Thus the density on $\mathcal F_{n-j}$ is
\[
 \frac{M p_{n-j}(S_{n-j})}{\E e^{-|\lambda S_n|}}
 \le\frac{.8}{.797(1-1.00001/a)}\sqrt{\frac a{a-z_1}} .
\]
Indeed $M$ equals $1/b$ or $\sqrt{1-b^2}/b$ for even or odd $n$. The second moment of the index under $\mu$ is $2/\sinh^2\lambda$ plus one for odd parity, by geometric summation. Apply the central bounds and $1-i^2/(2n)$ from \S\ref{kernel}. The grid checks $a-z_0>.01$ whenever this bound is used. Thus $n-j\ge (a-z_0)/\Delta>1000$. For the lower normalization, summing the central lower ratio against $\mu$ gives a relative loss at most $(2/\sinh^2\lambda+1)/(2n)\le1.00001/V$.
Couple the absolute scaled reference endpoint to an exponential $E$ of rate one. On odd parity round $E$ to the nearest positive odd multiple of $\lambda$. On even parity round $(E-h)_+$ to the nearest nonnegative even multiple. Indeed, for $m\ge0$ the even tail beyond $2m\lambda$ is
\[
 \frac{2e^{-2(m+1)\lambda}}{1+e^{-2\lambda}}
 = e^{-(2m+1)\lambda-h},
\]
and the odd tail beyond $(2m+1)\lambda$ is $e^{-2(m+1)\lambda}$. With a common independent fair sign this couples the endpoint to a standard Laplace variable $L'$ within $\lambda+h$, where $h\le\Delta/2$.

For standard normal $N$, Jensen's inequality gives
\[
 \Prob(|\sqrt{j+1}N-i|\le1)\ge 2e^{-(i^2+1/3)/(2(j+1))}/\sqrt{2\pi(j+1)} .
\]
The lattice mass is at most 1.004 times this for $j\ge1500$. For the permitted parity the normal cells have disjoint interiors. Within a cell the scaled walk differs from the corresponding normal value by at most $\lambda$. Monotonicity of $h_\theta$ lets us add this error to its argument. Thus, before the density factor and 1.004, use the bound
\[
 \E_N G_\theta(P-.00254-\sqrt{(j+1)\Delta}N),\qquad
 G_\theta(x)=\E h_\theta(L'-x),
\]
The loss is at most $\eta_*\lambda$ in \eqref{bridge}, $\lambda+h$ for the endpoint, $\lambda$ for the normal cell and $2\Delta$ for rounding time. Their sum is at most $2.502\lambda+2.5\Delta<.00254$. Round $2h_*$ down in multiples of $.005$, capped at 1.25, and use probability one if rounded to zero. For $x\le0$, $G_\theta=1-\theta e^x/[2(1+\theta)]$. Direct integration for $x\ge0$ gives
\[
 G_\theta(x)=\begin{cases}
 e^{-\theta x}/(1-\theta^2)-\theta e^{-x}/[2(1-\theta)]&\theta\ne1,\\
 (.75+.5x)e^{-x}&\theta=1.
 \end{cases}
\]

\paragraph{Tails.}
For $r>.25$ the integral beyond 256 is at most $4e^{-64}<10^{-12}$. For $r\le.25$ put $A_1=\min(a,256)$ and consider $z\ge.93A_1$. Use $w=.5$ here, so $p=.74999$, $d_r\ge.24999$, $g(T)>1$ for $T\ge21$. The line $dT+(p-d)z+1$, $d=.24$, lies below \eqref{hit} for $T>z$. Start \eqref{bridge} at $j=\lfloor t_0/\Delta\rfloor$, $t_0=A_1/2$. Then $\theta\ge.48$. Use $h_\theta(y)\le e^{sy}$ with $s=.47$. The density factor at $T_j\le V/2$ is at most 1.5. Since $\lambda+h<2\lambda$, the reference endpoint moment is at most $e^{2s\lambda}/(1-s^2)<1.29$ and the walk contributes at most $e^{s^2 T_j/2}$. Therefore
\[
 Q(J>rz)\le1.5(1.29)e^{-(sp-s^2/2)t_0-s(p-d)(z-t_0)-.997s}.
\]
Even dropping the discount, the tail integral is at most $.0291820$ using $t_0\ge11.5$, $z-t_0\ge9.89$. We allocate $.045$.

\paragraph{Numerical bounds.}
Use $r$ intervals of width $.01$ up to $.49$. Use the lower endpoints $a$ below for $V$, ending in an unbounded interval. Set $w=\max(.4,\min(1,.1+1.5R+c_0))$ with $c_0=0,.05,.10$ for $a\le35$, $35<a\le65$, $a>65$. The upper bounds for \eqref{integral} through $r=.43$, rounded up, are as follows.
\begin{center}\small
\begin{tabular}{lrrrrrrrrrrr}
\toprule
$a$&23&27&30&35&42&50&65&90&140&250&500\\
\midrule
Bound $\times10^3$&1339&1360&1404&1452&1493&1552&1615&1681&1741&1786&1847\\
$K_a\times10^3$&1345&1366&1409&1458&1498&1558&1620&1687&1746&1791&1852\\
\bottomrule
\end{tabular}
\end{center}
The maximum through $.49$ is 2.061. Consequently $1-H/O\le2.064r$ for all $r$, since $2.064(.49)>1$. See Appendix~\ref{replay} for the enclosures.

\paragraph{Excluding competitors.}
Let $B_*=\min(U,O)$. Gain at least $\max(\Y,\Z)$ requires
\[
 H\le B_*-(1-B_*)(e^{c/2}-1)/2\le B_*-.24975rb^2
\]
since $n>23\cdot10^6$ and $U<.001$. The central bound gives $O/b^2\le .8\cdot10^6 e^{-W/2}$. For $W\ge31.41$ we may compare to $\Z$ alone, replacing $B_*$ by $O<.001$. This is impossible since $2.064(.8)10^6e^{-31.41/2}<.24975$.

For $W<31.41$ and $r\le.43$, put $x=(30.30-W)_+$. By the trial bound on $U$ and $\log(4n)=v/2+\ell+\log(4\cdot10^6)-W/2$,
\[
 U/b^2\le u_a+1.00001x/(8a),\qquad
 u_a=.125+1.00001(1.5\log a+1.06)/(4a).
\]
For $W\ge30.30$ we have $v>27$ and $K_a u_a<.24975$ in every applicable column, contradicting $H\ge(1-K_a r)B_*$. Otherwise the normalization lower bound above gives $O/b^2\ge.197e^{x/2}$ using $nh-v/2<.00002$. At both $r=0,.43$ the table gives
$.197(1-K_a r)>\max(u_a-.24975r,1.00001/(4a))$.
Linearity and $e^{x/2}\ge1+x/2$ give the strict exclusion throughout.

\section{The crossing region}\label{middle}
It remains to treat $26.89<W<31.41$, $r>.43$, $0<t<1$. Put
\[
 A=nc_a-nh-\ell,\quad s=nh+\ell-nc,\quad
 K=\log[(.5+(\ell+.45)/v)/.8],\qquad \xi =s+K .
\]
We have $A>-.51$ by the bound on $a_n$, and $-.471<K<-.099$. Also
\[
 e^{nc_a}U=1+2n(1-a_n)>nc_a+.98>v/2+\ell+.45,\qquad
 e^{nh+\ell}O\le.8v
\]
by $\log^2(4n+1)/(4n)<.02$. If gain reaches the larger benchmark, then
$H/B_*\le(1+1/t)/2-(1/t-1)/(2B_*)$.
The right side increases with $B_*$. Raise it to the value at $U$ and apply \eqref{goal} with $s+\eta$ there replaced by $s+A$. Since $B_*\le U,O$ we obtain, for $z=A-K$,
\begin{equation}\label{target}
 e^KH_*\le\min(1,e^{-z})(1+\xi +z)\le 1+\max(\xi ,0).
\end{equation}
For $z\ge0$ the derivative is $-(\xi +z)e^{-z}$, giving the last inequality. For $\xi \le.119$ the second term in the minimum of Lemma~\ref{common} is exactly $e^{K+\ell-D}=.896/.8=1.12$ after scaling, exceeding $1.119$. Thus $H\ge e^{-nc}$ and equality in gain requires $t=a_n$.

\subsection{Moving the center}
For each row of the following table apply Lemma~\ref{odd} on $\alpha\le \xi \le\beta$. The last column gives a lower bound on the ratio of the two sides of \eqref{times}, rounded down.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$d$&$l$&$B$&$\alpha$&$\beta$&Ratio\\\midrule
1.04&1.041&2.02&.119&.214&1.0014941\\
1.15&1.156&2.43&.214&.39&1.0398704\\
1.30&1.322&3.10&.39&.66&1.0755218\\
1.50&1.558&4.22&.66&1&1.0586165\\
1.80&1.939&6.53&1&1.40&1.0431506\\
\bottomrule
\end{tabular}
\end{center}
Partition $v\ge23$ geometrically with ratio $1.025$, making the first cell starting above 800 unbounded. For a cell starting at $a$, let $k_0$ be $K$ at its right endpoint, using $\log(.625)$ at infinity. $K$ decreases and $R_d$ increases. Put
\[
 R=R_d(a),\quad D_0=\log((1+\beta)/R)-k_0+.0001,\quad D=\ell-D_0 .
\]
The checks below give $R e^\alpha>1+\alpha$ and the time comparison with $q_0=.76$. Use the center $y$ of Lemma~\ref{odd}. Multiply $N_m(y+x)$ by
$\min(1,e^{s-D_0})/(e^y M_n e^D)$.
The first cost dominates by the time ratio and $\min(1,e^{s-D_0})\le e^{(s-D_0)q}$. For the second use $N_m(z)\le e^{2d-1-z+mh}$, $y\ge d$ and $eM_n>e^{-D}$. Stopping gives
$e^K H_*\ge R\min(e^\xi ,e^{D_0+K})>1+\xi $,
since $e^\xi /(1+\xi )$ increases and the second alternative exceeds $1+\beta$.

\subsection{A tilted comparison above the last center interval}
Use \S\ref{tilt} with $d=1.6$, $l=1.681$, $B=4.90$, $\kappa =.91$, $c_0=1.498$, $\Gamma =\ell-c_0$. Then $\delta V=s-c_0>0$, $\delta<.27$ by $r>.43$, and $\Gamma /V<.141$.
On $.60\le T\le4$ an additional valid coefficient in \eqref{tiltbound} is
\[
 Q_0(T)=\frac{.801}{\sqrt T}\int_0^{1.69}\exp[-z^2/(2.0001T)]\,\dd z .
\]
Indeed replace $f_d$ on the positive half-line by the clipped identity $g(z)=\max(-l,\min(z,l))$. The odd convolution slope is bounded by the largest probability of an interval of length $2l$. For the remaining term, shift indices using monotonicity of $zg(z)$ on the positive half-line. Its coefficient is bounded by
\[
 \frac{\E[\lambda S_m g(\lambda S_m)]}{T}
 =\E\frac{g(\lambda S_{m-1}+\lambda)-g(\lambda S_{m-1}-\lambda)}{2\lambda}
 \le\Prob(|\lambda S_{m-1}|\le l+\lambda).
\]
The identity follows by conditioning on each increment in turn. For $j=m,m-1$, order points by distance from zero. The same number of central points as in any interval of length $2(l+\lambda)$ fit inside $[-l-3\lambda,l+3\lambda]$. Assign half-width $\lambda$ to each. As in the normal comparison above, Jensen's inequality costs a factor $e^{2/(3(j+1))}$. Now $.8\sqrt{m/j}\,e^{2/(3(j+1))}<.801$, $l+4\lambda<1.69$ and $2(j+1)\Delta\le2.0001T$. This proves the coefficient bound.

Use coefficient 1 through $.60$, then $Q_0$, then $B/T^{3/2}$ from 4 to $V$. The last range requires only the endpoints by log convexity. Through $T=4$ the first-cost ratio is bounded by $.9923190$. At $T=V$ its bound is
\[
 \kappa e^{.002+\Gamma}B/V^{3/2}
 =.91(4.90)e^{.002-1.498}(v/V)^{3/2}<.9989252.
\]
Hence the uniform bound is $.9989252<1$. Thus \eqref{init} holds.

\subsection{Initial values for both comparisons}
For $p=1$ or $d$ use cells with left ends $z=0,.004,\ldots,11.996$. Set $z_-=(z-.00101)_+$, $z_+=z+.00501$, $M=\max(|z_--p|,|z_+-p|)+.00101$ and
\[
 \PP(w)=.398\sum_z .004\min(z_-,e^{2d-1-z_+})
 e^{-M^2/(1.999a)}(1-e^{-1.999wz_-}),\qquad J(w)=\PP(w)/w.
\]
Assign each real point to the nearest accessible lattice point. Each receives length at most $2\lambda$ and a cell reaching zero contributes zero. By \eqref{pair} and $.797\sqrt{v/(V+\Delta)}/2>.398$, the scaled convolution $\sqrt v P^m F(p')$ is at least $\PP(w)$ for $m=n,n+1$. This sum is concave in $w$ and $J$ decreases.

In the moving-center check use $p=1,\delta=0$, evaluating $M_n$ at the rounded point $p'$ to obtain $eM_n v^{3/2}\ge.998J(1/a)$ since $2e^{-.00101}/(1+\cosh\lambda)>.998$. In \eqref{times} use $D/V\le(1.5\log a-D_0)/a$ and bound the last term at $a$ by decrease of $v^{-1.5(1-q_0)}$. This gives the table above.

For the tilted check take $p=d$ and
\[
 w=(s-c_0+d)/v,\qquad d/v\le w\le w_a=.070001+(1.5\log a+d-c_0)/a .
\]
The upper bound uses $nc>.43v$. The difference between $\kappa e^{K-.6}v\PP(w)$ and $1+\xi =vw+1+c_0-d+K$ is concave. At both endpoints the ratio
\[
 \kappa e^{K-.6}J(w)\frac{vw}{vw+1+c_0-d+K}
\]
decreases when $K$ is lowered to $k_0$, since the denominator exceeds one. At the left endpoint keep $vw=d$ and use $J(d/a)$. At the right keep $w=w_a$ and lower $v$ in the fraction to $a$. The certified lower bounds are $1.1680425$ and $1.0398891$. This contradicts \eqref{target} and completes the comparison of gains.

\section{The purchase decision}\label{price}
Let $\mathcal K$ be the compact class of mean-zero laws with at most two atoms. Write $\check P$ for reflection and $M(P)=\E_P[X(r_n(X)-1/2)]$ for the gain of sign majority. Thus $M(P)=M(\check P)\ge0$, with strict inequality unless $P$ is concentrated at zero. Closure under reflection means that complementing each sign observation and the final prediction preserves admissibility. Write $D_C(\pi)=\min_\rho\mathcal D(\pi,\rho)$ for the value at a prescribed purchase probability.

\begin{prop}[Majority at a prescribed purchase probability]\label{major}
For $0<b<1$, in either menu $F,A$, and more generally in any intermediate menu closed under reflection, sign majority conditional on buying attains
\begin{equation}\label{envelope}
 D_C(\pi)=\pi C+\left[\max_{P\in\mathcal K}
       \{\mathcal V(P)-\pi M(P)\}-C\right]_+ .
\end{equation}
The threshold is $G=\min\{M(P):P\in\mathcal K,\ \mathcal V(P)=L\}$.
\end{prop}
\begin{proof}
For any $P$, under $(P+\check P)/2$ the sign is fair given each nonzero magnitude. Reveal that magnitude and supply $n$ sign readings. One can simulate any adaptive tree by taking signs in order and generating each magnitude outcome independently with the known squared magnitude as success probability. The likelihood ratio for the sign of the latent draw favors the majority, which requires no magnitude information. At zero every prediction ties. Thus every rule satisfies
\[
 (R(P)+R(\check P))/2\le M(P).
\]
Reflection preserves the oracle value in the stated menus. Averaging the two regrets therefore bounds the worst regret below by the regret of majority at $P$. Majority attains these bounds pointwise in the paired comparison. By Section~3 it suffices to take $P\in\mathcal K$. Expanding the positive part in \eqref{reg}, the immediate oracle branch has maximum $\pi C$ since $M(\delta_0)=0$. This proves \eqref{envelope}.

Denote the displayed minimum in the threshold formula by $G_*$. For $C<G_*$, on a neighborhood of the maximizers $M-C\ge(G_*-C)/2$. On its compact complement, if nonempty, $[\mathcal V-C]_+$ is uniformly below $L-C>0$. Since $M\ge0$, buying with sufficiently small positive probability reduces worst regret strictly below $L-C$. For $G_*<C<L$ the minimizing pair gives $D_C(\pi)\ge L-C+\pi(C-G_*)$. For $C\ge L$ the law $\delta_0$ gives $D_C(\pi)\ge\pi C$. This proves the supremum claim, without specifying behavior at equality in general.
\end{proof}

\paragraph{The weak-signal boundary, including asymmetric intermediate menus.}
Return to $0<b\le10^{-3}$. All maximizing two-point laws from Sections~5--7 and their reflections are attained by fixed lists. Any intermediate menu has exactly these same maximizers by inclusion. As $M(P_t)=g_n(t)$ increases strictly for $t>0$, the minimum over them gives the two cases in Theorem~\ref{main}. The neighborhood argument uses only majority, and the lower bounds above use only the maximizing pair and $\delta_0$. They therefore apply even without closure under reflection.

\begin{prop}[Quantitative boundary penalty]\label{penalty}
In the regime of Theorem~\ref{main}, suppose $G<L$. Put $a=a_n$,
$F_n(t)=t^{2n}(2n+1+2nt)$, $B_n=F_n'(a)$,
$d_n=G/[a(1+a)]$ and $K_n=d_n^2/(2B_n)$. For every price and every purchase probability,
\[
 D_C(\pi)\ge L-C+\pi(C-G)+K_n\pi^2 .
\]
In particular at $C=G$ every positive purchase probability is strictly suboptimal. For $0<C<G$ every optimal probability satisfies
$0<\pi\le\min(1,(G-C)/K_n)$.
\end{prop}
\begin{proof}
Here $L=y_n(a)$ and $G=g_n(a)$, also when the two benchmarks tie. For $0\le u\le a$ we have $0\le y_n'(u)=(1-F_n(u))/(1+u)^2\le B_n(a-u)$ by convexity of $F_n$. Thus for $t=a-\delta\in[0,a]$,
\[
 L-y_n(t)\le B_n\delta^2/2,\qquad
 G-g_n(t)\ge \{r_n(a)-r_n(-1)\}\frac{\delta}{(1+a)(1+t)}
 \ge d_n\delta .
\]
The second estimate uses $r_n(t)\le r_n(a)$. The oracle can use only magnitudes on each of the reflected priors, while their average predictor gain is at most $g_n(t)$. Hence $D_C(\pi)\ge y_n(t)-C+\pi(C-g_n(t))$. Take $\delta=\pi d_n/B_n$, admissible since $aB_n\ge 2n F_n(a)=2n$ and $d_n\le1$. Substitution proves the bound. Comparing with no purchase gives the probability bound. If $G=L$, the point mass at zero already excludes buying at equality. This completes Theorem~\ref{main}.
\end{proof}

\section{Exact demand near the purchase threshold}\label{localprice}
Write $D_C^*=\min_{0\le\pi\le1}D_C(\pi)$. Unlike the price itself, a local demand formula requires control of priors that nearly maximize the gain.

\begin{thm}[Local demand]\label{demand}
Fix $n,b$ as in Theorem~\ref{main}. There exists $\varepsilon_0>0$ such that for $0<\varepsilon=G-C<\varepsilon_0$, every menu of that theorem has the same unique optimal purchase probability $\pi_C$ and the same minimax regret. Sign majority conditional on buying is optimal.
\begin{enumerate}
\item If $G<L$ (including $b=\beta_n$), set $a=a_n$, $A=-y_n''(a)=B_n/(1+a)^2>0$, $m=g_n'(a)>0$ and $t_C=g_n^{-1}(C)$. Then
\[
 \pi_C=\frac{y_n'(t_C)}{g_n'(t_C)}
       =\frac{A}{m^2}\varepsilon+O(\varepsilon^2),\qquad
 D_C^*=y_n(t_C)-C.
\]
The improvement over no purchase is
$L-C-D_C^*=A\varepsilon^2/(2m^2)+O(\varepsilon^3)$.
\item If $G=L$, then
\[
 \pi_C=1-C/L,\qquad D_C^*=C(1-C/L),\qquad
 L-C-D_C^*=\varepsilon^2/L.
\]
\end{enumerate}
The size of the neighborhood may depend on $n,b$.
\end{thm}

\begin{proof}
Write $V_A(t)=\mathcal V_A(P_t)$ and
$J(\pi)=\max_{P\in\mathcal K}(\mathcal V_A(P)-\pi M(P))$.
By Proposition~\ref{major}, majority gives an upper bound
$\pi C+[J(\pi)-C]_+$ for every menu, since its oracle has no more options than the adaptive oracle. We will match this bound using only fixed oracle actions.

\paragraph{Removing contractions.}
Write $P_{t,d}$ for the law of $dX$ with $X\sim P_t$, $0\le d\le1$. Reflection does not affect either term in $J$. By Section~3 and boundedness of the derivative of $M(P_{t,d})$ in $d$, the objective at $P_{t,d}$ minus that at $P_t$ is at most
\[
 -(1-d)(V_A(t)-\pi H_0),\qquad
 H_0=\max_{t,d\in[0,1]}|\partial_d M(P_{t,d})|.
\]
As $\pi\downarrow0$, maximizers can accumulate only at gain maximizers by uniform convergence on a compact set. There $V_A(t)=L>0$. Thus for all sufficiently small $\pi$ contractions may be omitted. If both $a_n$ and $1$ maximize the gain, a neighborhood of $1$ is excluded for positive $\pi$ since $g_n(1)>g_n(a_n)$ and $V_A(t)\le L$.

\paragraph{Interior maximizer.}
Suppose $G<L$. We claim that $V_A(t)=y_n(t)$ throughout a neighborhood of $a$. The bounds of Sections~5--7 apply to the strengthened overlap itself, hence the strengthened gain at $a$ is at most $L$, and all magnitudes attain it. Consider a pure tree in the original experiment whose first sign request occurs after zero or more magnitude successes and no failure. Simulate it in the strengthened experiment as in Section~3, drawing all private coins in advance. With probability $((1-a)/2)^n>0$ every sign slot uses a fresh draw from the negative law instead of the measured sign. Conditional also on these replacement draws, the all-success path contains at most $n-1$ magnitude readings. Its overlap alone is at least $a^{2(n-1)}$, strictly above $a^{2n}$. All other coin realizations give gain at most $L$. Consequently the original tree has gain strictly below $L$ at $a$. A tree that never asks for a sign before a magnitude failure can do no better than all magnitudes, at any $t$. Finiteness and continuity now prove the claim.

Choose a small closed interval about $a$ on which $y_n''<0$ and $g_n'>0$. For small $\pi\ge0$ the localized objective $y_n(t)-\pi g_n(t)$ has a unique interior maximizer $t(\pi)$ there by strict concavity and the implicit function theorem. In the tie case use this branch at $\pi=0$ as well. Thus
\[
 J(\pi)=y_n(t(\pi))-\pi g_n(t(\pi)),\qquad
 t'(\pi)=\frac{g_n'(t(\pi))}{y_n''(t(\pi))-\pi g_n''(t(\pi))}<0 .
\]
For $C$ close to $G$ this value exceeds $C$ since $L>G$. On the reflected pair at $t(\pi)$ the oracle can use all magnitudes. The average predictor gain is at most $g_n(t(\pi))$. Hence for every menu $D_C(\pi)=\pi C+J(\pi)-C$ locally. Its derivative $C-g_n(t(\pi))$ increases strictly and vanishes exactly at the stated $\pi_C$. This is the unique global minimum by convexity: the achievable pairs consisting of purchase probability and unconditional gains mix linearly, and worst regret is a supremum of affine functions of these pairs. Substitution gives the value. Taylor expansion using $a-t_C=\varepsilon/m+O(\varepsilon^2)$ gives both rates.

\paragraph{Endpoint maximizer.}
Suppose $G=L$. Now $O<U$ and $W>26.89$ by Section~5. We need a strictly positive linear gap from $t=1$. For small $r>0$ Section~6 gives $H\ge O(1-Kr)$ with $KO<.24975b^2$. Indeed for $W\ge31.41$ take $K=2.064$. For $30.30\le W<31.41$ take the applicable $K_a$ and use $O<U\le b^2 u_a$. The remaining range $W<30.30$ is impossible: the two strict comparisons at $r=0$ there imply $O/b^2\ge.197e^{x/2}>u_a+1.00001x/(8a)\ge U/b^2$.
Since $L=(1-O)/2$, we have
\[
 L-V_A(t)\ge\frac{t}{1+t}
 \left[H-O+\tfrac12(1-O)(e^{c/2}-1)\right]
 \ge\frac{t}{1+t}(.24975b^2-KO)r .
\]
Here $O<.001$, $c=r\Delta$, and $r=-2\log(t)/\Delta\ge2(1-t)/\Delta$. As $g_n$ is Lipschitz, this gap keeps the maximizer at $1$ for all sufficiently small $\pi$. Thus $J(\pi)=(1-\pi)L$. The priors $P_1$ and $\delta_0$ give the matching lower bound $\max\{(1-\pi)(L-C),\pi C\}$ for every menu and every $\pi$. Its unique minimum is at $1-C/L$, which lies in the range of equality for $C$ close enough to $L$.
\end{proof}

\paragraph{One reading at every price.}
For $n=1$ and $0<b\le10^{-3}$ the entire demand curve is
\[
 \pi_C=\min\{1,\max\{0,8(G-C)/b^2\}\},\qquad G=b/4 .
\]
Indeed $y_1(t)=t(1-t)$ and $g_1(t)=bt/2$. On $P_{t,d}$ the two actions give optimal gains $d^3y_1(t)$ and $d^2g_1(t)$, the latter equal to majority gain. After subtracting $\pi d^2g_1(t)$, the magnitude branch is at most $\max(0,y_1(t)-\pi g_1(t))$ since $d\le1$. The sign branch is bounded by $b/2$. Thus $J(\pi)=(1-\pi b/2)^2/4$ by maximizing the uncontracted quadratic. For $C<G$ this exceeds $C$ and minimizing the resulting quadratic in $\pi$ gives the formula. For $C\ge G$ apply Theorem~\ref{main}.

\section{A common demand curve at all prices}\label{globalprice}
The upper bound on the sensitivity in Theorem~\ref{main} is retained throughout this section. Write $a=a_n$, $y=y_n$ and $g=g_n$. We first obtain a range of prescribed purchase probabilities that does not require a small bound on $nb^2$.

\begin{prop}[A common regret envelope]\label{commonenv}
Suppose $G<L$. For every menu of Theorem~\ref{main}, every $C>0$ and
$0\le\pi\le\min(1,L/(2G))$,
\begin{equation}\label{globalenv}
 D_C(\pi)=\pi C+\left[\max_{0\le t\le a}\{y(t)-\pi g(t)\}-C\right]_+ .
\end{equation}
\end{prop}
\begin{proof}
Here $L=y(a)$ and $G=g(a)$. First, $\mathcal V_A(P_t)=y(t)$ on the entire interval $0\le t\le a$. To prove this, the case $t=0$ is immediate. For $0<t\le a$ we have $nc\ge nc_a=\log(2n+1+2na)$. When $v\le17$, the bound $B_s$ in Section~5 is below $\log(2n+1)$, giving $H\ge e^{-nc}$. When $v>17$ and $W\le26.89$, the same follows from $nc_a>nh+\ell+1.75$ and Lemma~\ref{common}. For $W\ge31.41$, Section~6 rules out a maximizing $a$. In the remaining region $U\le O$ since $\Y\ge\Z$. With the notation of Section~7,
\[
 e^A\ge \frac{e^{nc_a}U}{e^{nh+\ell}O}>
 \frac{v/2+\ell+.45}{.8v}=e^K .
\]
Hence $nc_a>nh+\ell+K>nh+D$ for $D$ in Lemma~\ref{common}, which gives the required lower bound on $H$. All magnitudes attain the resulting gain bound in the original experiment.

Put $h_n(x)=r_n(x)-1/2$. This odd function is concave on $[0,1]$. Indeed for $N=2k+1$ the largest odd integer at most $n$, a fair tie gives the same majority probability as at $N$ (discard a uniformly chosen reading when $n$ is even). Differentiating the binomial tail gives
\begin{equation}\label{majder}
 r_n'(x)=\tfrac12 bN {2k\choose k}4^{-k}(1-b^2 x^2)^k .
\end{equation}
It follows that $M(P_{t,d})=dt[h_n(dt)+h_n(d)]/(1+t)\ge d^2g(t)$. Also $g(t)/y(t)=(r_n(t)-r_n(-1))/(1-t^{2n})$ is increasing for $0<t\le a$. By the contraction bound of Section~3, for such $t$ the adaptive objective is at most $d y(t)-\pi d^2g(t)$. This is nondecreasing in $d\in[0,1]$ because $2\pi g(t)\le y(t)$. For $t>a$ the same argument uses $dL-\pi d^2G\le L-\pi G$, by monotonicity of $g$. Thus the adaptive maximum in \eqref{envelope} reduces to \eqref{globalenv}. For any intermediate menu majority gives the same upper bound. A reflected pair at a maximizing $t$ with the all-magnitude oracle, together with the alternative prior $\delta_0$, gives the matching lower bound.
\end{proof}

\begin{thm}[All prices under a sensitivity-budget condition]\label{global}
Let $0<b\le10^{-3}$ and $v=nb^2\le .45$. Then $G<L/2$ and \eqref{globalenv} holds for every $0\le\pi\le1$. All menus of Theorem~\ref{main} have the same minimax regret and the same unique optimal purchase probability at every price. For $C\ge G$ the probability is zero. For $0<C<G$ it is
\[
 \pi_C=\min\{1,y'(t_C)/g'(t_C)\},\qquad t_C=g^{-1}(C).
\]
Equivalently, let $t_1\in(0,a)$ solve $y'(t_1)=g'(t_1)$. Purchase is certain for $C\le g(t_1)$ and strictly randomized for $g(t_1)<C<G$.
\end{thm}
\begin{proof}
We give explicit slack for $4\Z<1-a^{2n}$. For $n\le10000$ the score of the $n$ signs at $x=0$ is $b$ times their centered $\pm1$ sum. Its variance is $v$, and the majority indicator has variance $1/4$. Differentiating the expectation and applying Cauchy--Schwarz gives $\Z=h_n(1)\le r_n'(0)\le\sqrt v/2\le.05$. Also $a^{2n}\le1/(2n+1)$.

For $n>10000$, the central mass estimate of Section~4 in \eqref{majder} gives $r_n'(0)\le .4 bN/\sqrt{N-1}\le .40004\sqrt v$. As $.9998n\le2k\le n$, using $1-z\le e^{-z}$ and $e^{-z}\le1-z+z^2/2$ for $z\ge0$ yields
\[
 4\Z\le1.60016\sqrt v\,(1-.9998v/6+v^2/40)<.999<1-a^{2n}.
\]
The middle expression is increasing through $.45$ by differentiation, and $\sqrt{.45}<.671$. Since $a$ maximizes $y$, $\Y\ge y(1/2)\ge1/4>\Z$, so $L=\Y$, $G=g(a)$ and $2G/L\le4\Z/(1-a^{2n})<1$. Proposition~\ref{commonenv} applies.

For $C<G$ the positive part in \eqref{globalenv} is active since $L-\pi G\ge L-G>G$. On $[0,a]$ the ratio $y'/g'$ decreases strictly from $1/\Z>1$ to zero. In fact its numerator after cancellation is $1-F_n(t)$ and its denominator is
$r_n(t)-r_n(-1)+t(1+t)r_n'(t)$, with derivative
\[
 (1+t)(2r_n'(t)+t r_n''(t))=
 2(1+t)r_n'(t)\left(1-\frac{kb^2t^2}{1-b^2t^2}\right)>0
\]
by $v\le.45$. Hence the maximizing $t_\pi$ is the unique solution of $y'/g'=\pi$ and decreases strictly with $\pi$. The derivative of $D_C(\pi)$ on $(0,1)$ is $C-g(t_\pi)$ and increases strictly. Its zero or the endpoint $1$ gives the formula. For $C\ge G$ use Theorem~\ref{main}.
\end{proof}

Thus even when adaptation improves a particular prior as in Theorem~\ref{localgap}, its advantage can disappear from the entire purchase curve. We next extend the common curve, allowing the immediate oracle action to bind.

\section{Extending the common curve and testing its limits}\label{extension}
\begin{thm}[A larger all-price range]\label{extended}
For $0<b\le10^{-3}$ and $v=nb^2\le .56$, equation~\eqref{globalenv} holds for every purchase probability. All menus of Theorem~\ref{main} share the same unique optimal purchase probability and minimax regret at every price. For $C\ge G$ the probability is zero. For $0<C<G$ write
\[
 J_0(p)=\max_{0\le t\le a}\{y(t)-p g(t)\},\qquad
 p_b=\begin{cases}1&J_0(1)\ge C,\\ J_0^{-1}(C)&J_0(1)<C.\end{cases}
\]
Then $\pi_C=\min\{p_b,y'(t_C)/g'(t_C)\}$, with $g(t_C)=C$.
\end{thm}
\begin{proof}
Only $.45<v\le.56$ needs a new estimate. Then $n>450000$ and $N$ in \eqref{majder} is at least 450001. Write $h=h_n$ locally and $s(x)=h(x)+xh'(x)$. The derivative calculation in Section~\ref{globalprice} shows $s$ is increasing on $[0,1]$, since $kb^2/(1-b^2)<1$. Also $r_n'(0)\le .39901\sqrt v$: the central mass at $N-1$ is at most $\sqrt{2/(\pi(N-1))}$ by integrating $\cos^{N-1}u\le e^{-(N-1)u^2/2}$ on $[0,\pi/2]$ with factor $2/\pi$. In this mass estimate $\pi$ denotes the circle constant. Using $2k\ge .99999n$ and integrating as before gives
\[
 2s(1)\le .79802\sqrt v\left(1-.99999v/6+v^2/40+
 e^{-.99999v/2}\right)<.998<1-a^{2n}.
\]
Both terms after multiplication by $\sqrt v$ increase up to $.56$; use $\sqrt{.56}<.74834$ and $e^{-.55999/2}<.756$. Here $\Z\le .39901\sqrt v<.30$ while $\Y\ge y(.9)>.4$, so $G<L$.

For $0<t\le a$ the derivative of $M(P_{t,d})$ in $d$ is
$t[s(dt)+s(d)]/(1+t)<y(t)$. Thus the upper bound $d y(t)-\pi M(P_{t,d})$ increases in $d$ even at $\pi=1$. For $t>a$ use $dL-\pi M(P_{a,d})$ since $M(P_{t,d})$ increases in $t$. This proves \eqref{globalenv} by the same reflected lower bounds as in Proposition~\ref{commonenv}.

For the entire range $v\le.56$, the same derivative argument as in Theorem~\ref{global} gives the unique maximizer $t_p$ of $J_0(p)$ with $y'(t_p)/g'(t_p)=p$. Thus $J_0'(p)=-g(t_p)<0$ in the interior. Until $p_b$, regret has strictly increasing derivative $C-g(t_p)$; beyond $p_b$ it increases with slope $C$. This yields the stated minimum, including the case of a corner.
\end{proof}

\subsection{A uniform bound without a weak-signal assumption}
Return to any $0<b<1$. For $0\le p\le1$ set
\[
 f_p(x)=x(1/2-p h_n(x)),\quad B_p=\max_{0\le x\le1} f_p(x),
 \qquad E_n(u)=\tfrac12(u+e^{-nu^2/2}),\quad 0<u\le1.
\]
\begin{thm}[Uniform regret comparison]\label{uniform}
Every menu between $F$ and $A$ satisfies
\[
 pC+[B_p-E_n(u)-C]_+\ \le D_C(p)\le\ pC+[B_p-C]_+ .
\]
Thus any two such menus differ in minimized regret by at most $E_n(u)$, uniformly over prices and sensitivities. For $n\ge2$, $u=\sqrt{\log(n)/n}$ gives the bound $(\sqrt{\log n}+1)/(2\sqrt n)$.
\end{thm}
\begin{proof}
For a prior on $x,-d$ with $0<x\le d\le1$, even revealing the latent draw gives gain only $xd/(x+d)$. Subtracting the majority term yields
\[
 \frac{xd}{x+d}(1-p[h_n(x)+h_n(d)])
 =\frac{d f_p(x)+x f_p(d)}{x+d}\le B_p .
\]
Apply Proposition~\ref{major} to the adaptive upper bound. For the lower bound, $0\le xh_n'(x)\le h_n(x)\le1/2$ by concavity, so $|f_p'|\le1/2$. Choose $d$ maximizing $f_p$. If $d\le u$, $B_p\le u/2$ and $\delta_0$ suffices. Otherwise take $x=d-u$. The last weighted average is at least $B_p-u/2$. The all-magnitude oracle loses at most
\[
 \frac{xd}{x+d}\left(xd+\sqrt{(1-x^2)(1-d^2)}\right)^n
 \le \tfrac12 e^{-nu^2/2}
\]
relative to revelation: bound the smaller leaf likelihood by the geometric mean and multiply the single-reading affinities. The two unit vectors $(x,\sqrt{1-x^2})$ and $(d,\sqrt{1-d^2})$ have distance at least $u$. The reflected pair and $\delta_0$ give the lower bound. Taking minima preserves the uniform additive bound.
\end{proof}

\subsection{A finite obstruction to removing contractions}
Take $n=10^6$, $b=.001$ and $p=1$. Even with full revelation, the objective $\mathcal V-M$ on any uncontracted pair $t,-1$ is below $.1683$. On the contracted pair $.74,-.76$ an all-magnitude list already gives a value above $.1692$. Thus at, for example, $C=.1$ one cannot restrict the majority regret calculation to uncontracted pairs. This does not separate the two menus.

Here are rational details. Equation~\eqref{majder} and the central mass bounds give
\[
 .39849 e^{-.500001 x^2}\le h_n'(x)\le .40001 e^{-.49999 x^2}
\]
by $-z/(1-z)\le\log(1-z)\le-z$. Denote by $l(x),u(x)$ the integrals from zero of the lower and upper expressions with the exponentials replaced respectively by their degree-three and degree-two Taylor polynomials in the exponent. Then $l\le h_n\le u$. With mesh width $.001$, at each left endpoint $z$ from zero through $.999$ one has $(z+.001)(.5-l(z))<.171$; also $.5-l(1)<.1592$. Consequently $f_1(t)<.171$ throughout. For $t\ge .3$, the weighted average in Theorem~\ref{uniform} is below $(10(.171)+3(.1592))/13<.1683$; for smaller $t$ use $3(1-l(1))/13$. At $x=.74,d=.76$ the all-magnitude objective is at least
$xd(1-u(x)-u(d)-10^{-6})/(x+d)>.1692$ since $e^{-200}<10^{-6}$.

This separation survives minimization over purchase probabilities. At $C=.1$ buying surely and using majority gives worst regret below $.1683$ if the priors are restricted to uncontracted pairs and their reflections (including $\delta_0$). In the full problem the contracted pair above has $M\ge xd(l(x)+l(d))/(x+d)>.20$. Writing $V_Y$ for its all-magnitude gain, every rule has worst regret at least
\[
 V_Y-C+p(C-M)\ge V_Y-M>.1692
\]
by averaging the two reflected regrets. The script \texttt{scale.py} checks these comparisons. Section~\ref{simulation} resolves two price ranges at $v=1$.

\section{Sensor simulation and two price ranges at unit scale}\label{simulation}
For a mean-zero pair with atoms $x,-d$, $0<x\le d\le1$, let
$\delta=d-x$, $u=xd$ and $w=u/(x+d)$. We say one sensor simulates the other if a randomized transformation of its output reproduces both conditional laws of the other sensor.

\begin{prop}[Binary simulation]\label{binarysim}
The sensor $Y$ simulates $Z$ exactly when $\delta\ge b\max(u,1-u)$. Conversely $Z$ simulates $Y$ exactly when $\delta\le b\min(u,1-u)$. Whenever either condition holds the fixed and adaptive oracle gains agree for that prior at every horizon.
\end{prop}
\begin{proof}
For $\delta>0$ the two linear equations for the probabilities of reporting a sign success, given a magnitude outcome of zero or one respectively, have the unique solution
\[
 \tfrac12(1+bu/\delta),\qquad \tfrac12(1-b(1-u)/\delta).
\]
When $\delta=0$ the magnitude laws coincide and cannot reproduce distinct sign laws. In the other direction the two probabilities of reporting magnitude success given a sign outcome of zero or one are $u+\delta/b$ and $u-\delta/b$. Requiring both probabilities in each construction to lie in $[0,1]$ proves the criteria. A fixed list of the simulating sensor can implement every adaptive tree with independent auxiliary randomness at each step. This argument concerns a prior known to the oracle.
\end{proof}

\begin{thm}[Unit scale]\label{unit}
Let $n\ge10^6$ be an integer and $b=1/\sqrt n$. For every menu in Theorem~\ref{main}, the minimized regret and the unique optimal purchase probability coincide across menus whenever
\[
 0<C\le .20\qquad\text{or}\qquad C\ge .2075 .
\]
Purchase is certain for $0<C\le .1699$. At any prescribed purchase probability $p\in[0,.857]\cup[.88,1]$ the regret $D_C(p)$ agrees across menus for every price.
\end{thm}
\begin{proof}
Write $h=h_n$ and $s(x)=h(x)+xh'(x)$. Throughout this proof $J(p)$ denotes the adaptive maximum of $\mathcal V_A(P)-p M(P)$ over $\mathcal K$, before the positive part in \eqref{envelope}. We use
\begin{equation}\label{unitder}
 .398941 e^{-x^2/2}\le h'(x)\le .398944 e^{-.499999 x^2}\qquad(0\le x\le1).
\end{equation}
Indeed with $N=2k+1$ as in \eqref{majder}, the central mass $c_k={2k\choose k}4^{-k}$ satisfies
$2/(\pi(2k+1))\le c_k^2\le 2/(\pi\,2k)$.
These follow by comparing the integrals of $\cos^{2k}z$ on $[0,\pi/2]$ to the adjacent odd powers, using integration by parts. Now $N/n\ge .999999$, $N/(N-1)\le 10^6/999999$ and $.499999\le k/n\le k/(n-1)\le.5$. Use the logarithm bounds in Section~\ref{extension}. In particular $h(1)<.4<y(.9)$, so $G<L$. Moreover $h'\le s'\le2h'$ by $2k\le n-1$.

\paragraph{Small purchase probabilities.}
The bounds below give $2(.857)s(1)<.99981<1-a^{2n}$.
The contraction derivative argument of Theorem~\ref{extended} therefore proves \eqref{globalenv} through $p=.857$; here the derivative of $M$ is multiplied by $p$. Since $f_p'(x)=1/2-p s(x)>0$ there, $J(.857)\le B_{.857}=.5-.857h(1)<.2075$. At $C\ge.2075$, $p=.857$ gives regret $.857 C$ while any larger probability costs at least $pC$ at $\delta_0$. On the remaining interval the strict decrease of $y'/g'$ used in Theorem~\ref{global} still holds since $kb^2/(1-b^2)\le1/2$. Thus before the positive part vanishes regret has strictly increasing derivative, and afterwards it increases with slope $C$. This gives uniqueness, including an endpoint minimum.

\paragraph{Large purchase probabilities.}
Fix $.88\le p\le1$. From \eqref{unitder},
\[
 .21<-f_p''(x)<.8,\qquad s(.75)<.5,\qquad .88s(.944)>.5 .
\]
The unique maximizer $z$ of $f_p$ lies between $.75$ and $.944$. Take the pair $x=z-.003$, $d=z+.003$. The weighted average in Theorem~\ref{uniform} is at least $B_p-.8(.003)^2/2$ by Taylor's theorem. The all-magnitude loss from full revelation is at most $e^{-18}/2$, giving
\[
 J(p)>B_p-.000004 .
\]
For any maximizing pair, put $m=2w$. The weighted mean of $x,d$ with weights $d/(x+d),x/(x+d)$ is $m$. Concavity bounds the full-revelation objective by $f_p(m)$, so $.21(m-z)^2/2<.000004$. Hence $|m-z|<.0065$, $w>.37$ and $M\ge m h(m)>.74h(.74)>.20$.

Suppose $Y$ cannot simulate $Z$ at this pair. Then $\delta<b\max(u,1-u)\le .001$ and $d\le m+\delta<.952$. The affinity (sum of square roots of products of the two outcome probabilities) for $Y$ is at least
\[
 1-\frac{\delta^2}{2(1-d^2)}>1-4.4/n .
\]
Indeed the derivative of the unit vector in Theorem~\ref{uniform} has norm at most $1/\sqrt{1-d^2}$ on $[x,d]$. If $d\le.8$ use $n\delta^2\le1$; otherwise $x>.799$, $u>1/2$ and $n\delta^2\le d^4$. For $Z$ the affinity is at least $\sqrt{1-b^2}$ by comparison with the extreme pair $1,-1$ (the square-root vectors lie on the first-quadrant unit circle, and their angle is largest at the extreme pair).

At each node of a pure adaptive tree the same lower bound $1-4.4/n$ holds. Summing over children and inducting gives leaf affinity at least $(1-4.4/n)^n$. By Cauchy--Schwarz applied to the square roots of the smaller and larger likelihoods, the leaf overlap is at least half the squared affinity. Thus every oracle loses at least
\[
 \tfrac12 w(1-4.4/n)^{2n}>.37 e^{-9}/2>.000004
\]
relative to full revelation, a contradiction. Consequently every adaptive maximizing pair admits simulation by $Y$. The all-magnitude list on the pair and its reflection, together with $\delta_0$, now matches the adaptive upper bound for every menu.

\paragraph{Minimizing over the purchase probability.}
For $C\le.20$, $J(.88)\ge f_{.88}(.943)-.000004>.20$. A maximizing pair at $.88$ and its reflection give a lower supporting line of slope $C-M<0$ there in every menu. This excludes smaller probabilities. On $[.88,1]$ the active branch $pC+J(p)-C$ decreases strictly: use a maximizing pair at the larger of two probabilities, where $M>.20$. The other branch $pC$ increases strictly. Their maximum is uniquely minimized at the crossing $J(p)=C$, or at $1$ if $J(1)\ge C$. Finally $J(1)\ge f_1(.75)-.000004>.1699$.
\end{proof}

\paragraph{Rational checks.}
The script \texttt{cert.py} bounds $h'$ in \eqref{unitder} by replacing the lower and upper exponentials by Taylor polynomials of degree nine and eight in their exponents and integrates these bounds from zero. It checks the margins, including $e^{-18}$ by reciprocating a positive partial sum, and tests the two simulations on 3,280 rational pairs of parameters. The interval $.20<C<.2075$ is not decided by this theorem.

\section{Demand bounds in the remaining price interval}\label{strip}
Continue with $n\ge10^6$ and $b=1/\sqrt n$. For $i=F,A$ write
$J_i(p)=\max_{P\in\mathcal K}(\mathcal V_i(P)-pM(P))$.
By Proposition~\ref{major}, $D_{C,i}(p)=pC+[J_i(p)-C]_+$.
The same two expressions for $F$ and $A$ bound the regret of any intermediate menu from below and above, respectively: average over a reflected pair using fixed oracle actions for the lower bound, and use majority for the upper bound.

\begin{thm}[Directional comparison at unit scale]\label{direction}
For every $C>0$, the optimal purchase probabilities for $F$ and $A$ are unique. They satisfy
\[
 0\le p_A-p_F\le\frac1{3n},\qquad
 0\le D_{C,A}^*-D_{C,F}^*\le\frac{.1}{n}.
\]
At $C\le .20409$ or $C\ge .20742$ both differences are zero, and all intermediate menus share these optima. Section~\ref{block} proves strict inequality on a subinterval.
\end{thm}

\paragraph{A bound for adaptive trees.}
Suppose the two conditional outcome laws at each node have positive masses $P_i,Q_i$, affinity $\rho=\sum_i\sqrt{P_iQ_i}\ge 1-A_0/n>0$ and $|\ell_i|=|\log(P_i/Q_i)|\le .043$. Generate the path by using probabilities $\sqrt{P_iQ_i}/\rho$ at each node. Under this law the conditional expectations satisfy
\[
 \E\sinh(\ell/2)=0,\qquad \E\cosh(\ell/2)=1/\rho,\qquad
 \E\ell^2\le 8(1/\rho-1).
\]
Here and below these moment statements condition on the preceding history. Since $|2\sinh(u/2)-u|\le |u|^3/23$ on this interval by Taylor's theorem, $|\E\ell|\le .043\E\ell^2/23$. Put $R=A_0/(1-A_0/n)$. Subtracting the conditional means gives orthogonal increments whose total variance is at most $8R$. Thus the expected absolute sum of the original log ratios is at most $\sqrt{8R}+.043(8R)/23$. On a path the smaller likelihood divided by its generating probability equals $(\prod\rho)\exp(-|\sum\ell|/2)$. Using $(1-A_0/n)^n\ge e^{-R}$ and Jensen gives the leaf overlap bound
\begin{equation}\label{tiltpath}
 \exp[-R-\sqrt{2R}-.043(8R)/46].
\end{equation}
This argument uses no independence between successive choices of sensor.

\begin{proof}[Proof of Theorem~\ref{direction}]
Set $p_0=.85715$, $p_1=.8671$, $l=\log n$, and retain $h,s,f_p,B_p$ from the preceding sections. The numerical margins below follow from \eqref{unitder}; the rational checks are in \texttt{strip.py}. Since $2p_0s(1)<1-1/2000001$, the small-probability argument of Theorem~\ref{unit} extends through $p_0$, with $J_A(p_0)\le .5-p_0h(1)<.20742$. It remains to control $p_0\le p\le .88$.

\paragraph{A pair near the maximum.}
The maximizer $z$ of $f_p$ satisfies $.94<z\le1$ since $.88s(.94)<.5$. For $p\ge p_1$ we have $z<.9735$ since $p_1s(.9735)>.5$. On $[0,1]$ we have $-f_p''>.205$, and on $[.936,1]$ we have $-f_p''<.26$ by
$s'(x)=h'(x)(2-2kb^2x^2/(1-b^2x^2))$.
Write $\theta=\arccos z$, $\alpha=\sqrt{(l+6)/(2n)}<.00315$, and $\phi=\max(\theta,\alpha)$. Take
\[
 x=\cos(\phi+\alpha),\qquad d=\cos(\phi-\alpha).
\]
Both are within $\alpha(\sin\theta+2\alpha)$ of $z$, by Taylor expansion if $\theta\ge\alpha$ and $1-\cos(2\alpha)\le2\alpha^2$ otherwise. In particular $x>.936$. Their magnitude affinity is $\cos(2\alpha)$, so the loss in Theorem~\ref{uniform} is at most $e^{-2n\alpha^2}/2<.00125/n$. If $z=1$, the one-sided derivative at $1$ is at most $.5-p_0s(1)<.00002$; otherwise $f_p'(z)=0$. Taylor expansion therefore gives
\begin{equation}\label{angular}
 B_p-J_F(p)\le E=
 .13\alpha^2(\sin\theta+2\alpha)^2+
 2\alpha^2 f_p'(z)+.00125/n
 <.016\alpha^2+.00125/n\le .16\cdot10^{-6}.
\end{equation}
Here $\sin\theta<.3412$ and $(l+6)/n$ decreases. For a maximizing pair of either menu put $m=2w$. As in Section~\ref{simulation}, $f_p(m)\ge B_p-E$. Thus
$|m-z|\le\sqrt{2E/.205}<.00125$, $w>.469$ and $M\ge m h(m)>.938h(.938)>.30$.

\paragraph{Exact agreement above $p_1$.}
If a maximizing adaptive pair fails the first simulation criterion, $\delta=d-x<1/\sqrt n$, so $x>.937$ and $d\le z+.00225$. If $d\le .976$, then $u=xd>1/2$, whence $n\delta^2\le d^4$. The magnitude affinity is at least $1-9.6/n$ since $.976^4/[2(1-.976^2)]<9.6$. The absolute log ratios for that sensor are bounded by $2\delta/x$ and $2\delta/(1-d^2)$, both below $.043$. The sign sensor satisfies the same bounds on affinity and absolute log ratio by $\sqrt{1-b^2}$ and $\log((1+b)/(1-b))$. In \eqref{tiltpath} take $A_0=9.6$, so $R<9.61$. The loss relative to revelation exceeds $.469e^{-14.1}>.16\cdot10^{-6}$, contradicting \eqref{angular}. Thus failure requires $d>.976$. This is impossible when $p\ge p_1$, since $.9735+.00225<.976$. Consequently $J_A=J_F$ on $[p_1,.88]$ by Proposition~\ref{binarysim}, and on $[.88,1]$ by the same simulation argument in Theorem~\ref{unit}.

\paragraph{Size of a possible gap.}
Suppose $J_A(p)>J_F(p)$. Then simulation must fail at an adaptive maximizing pair. We claim $1-d^2<.8/l$. Otherwise use $A_0=.625l$ by the magnitude affinity bound, with $2\delta/(1-d^2)\le2.5l/\sqrt n<.043$. Now $R<.626l$ and $\sqrt{2R}<.302l$ since $l>13.8$. The loss exceeds $.469e^{-.94l}>E$, using $.469(1+.06l)>.008(l+6)+.00125$. This proves the claim.

Moreover $l|d-z|\le l(1/\sqrt n+\sqrt{2E/.205})<.035$, by the last bounds of \eqref{angular} and decrease of $l\sqrt{(l+6)/n}$ for $l\ge13.8$. Hence $\sin^2\theta<.87/l$. If $z=1$, then $2p s(1)>1-a^{2n}$, since the reverse inequality would give the common envelope by the contraction derivative argument. Thus $f_p'(1)<1/(4n)$ using $a^{2n}\le1/(2n+1)$. In \eqref{angular} use $2\alpha\sqrt l<.024$ and $(l+6)/(2l)<.718$ to get
\[
 nE<.13(.933+.024)^2(.718)+.000005+.00125<.1 .
\]
This gives $0\le J_A-J_F\le .1/n$ everywhere, and taking the positive part and minimizing preserves the regret bound.

\paragraph{From gains to probabilities.}
For $C\ge J_A(p_0)$ larger probabilities than $p_0$ are excluded by the immediate oracle action, and the common solution is unique as in Theorem~\ref{unit}. For $C\le J_A(p_1)$ the reflected maximizing pair at $p_1$ gives a supporting line with slope $C-M<0$ in every menu, since $M>.30$ and $J_A(p_1)\le J_A(p_0)<.20742$. This excludes smaller probabilities. Also $J_A(p_1)\ge f_{p_1}(.9735)-.16\cdot10^{-6}>.20409$.

On $[p_1,1]$ the common function $J_A$ has no affine segment. Otherwise choose an interior point of such a segment and a maximizing pair there. This pair has $0<x<d$ and admits simulation by magnitudes. A fixed all-magnitude rule with a fixed optimal terminal decision gives an affine minorant touching at that point, hence throughout the segment. Varying $x$ at fixed $d$ forces the derivative of its gain minus $pM$ to vanish at this same $x$ for two distinct $p$, impossible because $\partial_x M>0$. Thus the maximum of the strictly convex active branch and the strictly increasing immediate branch has a unique minimum.

For intervening prices each of $J_F,J_A$ crosses $C$ once on $[p_0,p_1]$: for $p<q$ there, $J_i(p)-J_i(q)\ge(q-p)M_q>.30(q-p)$ by a maximizing pair at $q$. At the crossing $D_{C,i}$ is uniquely minimized, since the reflected pair excludes all smaller probabilities and the immediate branch excludes larger ones. The order of the two functions gives $p_F\le p_A$, and their gap divided by $.30$ bounds $p_A-p_F$. This proves the theorem.
\end{proof}

\section{A strict difference in demand}\label{block}

\begin{thm}[Strict purchase comparison]\label{strictdemand}
For every integer $n\ge 10^6$ with $b=1/\sqrt n$ there is a price interval of length greater than $.0013/\log n$ on which
\[
 n^{-106}<p_A-p_F<.04/n,\qquad
 D_{C,A}^*-D_{C,F}^*=C(p_A-p_F)>0.
\]
At $n=10^6$ this holds throughout $[.20702,.20707]$.
\end{thm}

The argument optimizes over priors in the fixed menu first. It suffices to improve a fixed optimizer at its own worst prior; the adaptive worst prior need not be identified. The improvement below uses a single conditional change of the final block of measurements.

\begin{proof}
Retain the notation of Section~\ref{strip}. Put $l=\log n$ and take
\[
 1-.048/l\le z\le1-.035/l,\qquad p=p(z)=1/(2s(z)).
\]
By \eqref{unitder} and the rational checks below, $.85715<p<.8671$, and $f_p$ is maximized at $z$. Write $p_-$ and $p_+$ for the smallest and largest such probabilities. Since $s'\ge h'>.24$ we have $-p'(z)=2p^2s'(z)>.34$.

\paragraph{Localizing the fixed optimizer.}
Choose a pair maximizing $J_F(p)$ and reflect if necessary to put the atoms at $x,-d$, $0<x\le d\le1$. Its gain is positive by the angular witness in \eqref{angular}. Here $\sin^2\theta\le.096/l$, $f_p'(z)=0$, $2\alpha\sqrt l<.024$ and $(l+6)/(2l)<.718$. Thus
\[
 n(B_p-J_F(p))\le .13(.31+.024)^2(.718)+.00125<.012.
\]
For $m=2xd/(x+d)$ and $\delta=d-x$, expand $f_p$ around its maximum using $-f_p''>.205$. Applying the weighted average in Theorem~\ref{uniform} gives
\[
 \tfrac{.205}2\left[(m-z)^2+\frac{xd}{(x+d)^2}\delta^2\right]
 \le B_p-J_F(p)<.012/n .
\]
Hence $|m-z|<.343b$, $m>.996$, $x\ge m/(2-m)>.99$ and $xd/(x+d)^2>.247$. It follows that $\delta<.69b$. Each atom magnitude differs from $m$ by at most $\delta/1.99$, so both differ from $z$ by less than $.69b$. Since $lb<.01382$,
\begin{equation}\label{atomwindow}
 .995<1-.058/l<x\le d<1-.025/l,\qquad
 .049/l<1-d^2\le 1-x^2<.116/l .
\end{equation}

In fact $\delta>.15b$. Otherwise the magnitude affinity is at least $1-\delta^2/[2(1-d^2)]>1-.23l/n$; the sign affinity satisfies the same bound. The overlap of any fixed list is at least half its squared affinity, hence at least $\tfrac12(1-.23l/n)^{2n}\ge\tfrac12 e^{-.47l}$. Multiplication by $w=m/2>.49$ gives a loss from full revelation exceeding $.012/n$, which is impossible.

\paragraph{An adaptive improvement for every fixed count.}
Use log likelihoods of the positive atom relative to the negative atom. The equal gain weights in Section~3 make zero the decision threshold. The following intervals for one-step log increments follow by bounding $\log(u/v)$ between $(u-v)/u$ and $(u-v)/v$ for $u>v>0$:
\[
\begin{array}{c|cc}
 &\text{positive increment}&\text{absolute negative increment}\\ \hline
 Y & (35b,.39) & (.30b,1.39b)\\
 Z & (1.98b,2.01b) & (1.98b,2.01b)
\end{array}
\]
Indeed the positive magnitude increment is $\log((1-x^2)/(1-d^2))$, between $\delta(x+d)/(1-x^2)$ and $2\delta/(1-d^2)$. The negative magnitude increment has absolute value $2\log(d/x)$. For signs use $b(x+d)/(1\pm b)$ as lower and upper bounds. Each outcome has probability at least $.04/l$ under either atom.

A pure optimal fixed list exists. Use its optimal terminal predictions, and permute its independent readings to reserve $r=\lceil\sqrt n\rceil$ identical readings of a most frequent type at the end. Then $1\le rb\le1.001$. Among prefixes of length $n-r$, the smallest log likelihood ratio is below $-100$ and the largest above $100$ since $(n-r).30b>100$. Starting with the smallest, flip one outcome at a time to the positive increment. The resulting sequence is increasing with jumps below $.4$. Consequently both intervals below contain attainable prefix values.
\begin{itemize}
\item If the reserved block is $Y$, choose a prefix in $[1.45,1.90]$. Even all negative increments leave the original decision positive, since $1.39rb<1.45$. Replace this block by signs on that prefix only. All negative sign increments now give a final log ratio below $-.05$.
\item If the reserved block is $Z$, choose a prefix in $[-5,-4]$. Even all positive sign increments leave the original decision negative. Replace this block by magnitudes on that prefix only. All magnitude failures give a final log ratio above $.05$.
\end{itemize}
On the selected prefix, retaining the original constant prediction after the switch preserves its expected contribution. Flipping that prediction only on the stated new leaf improves the gain by $w$ times the absolute difference of its two conditional path probabilities. The smaller probability is at least $(.04/l)^n$, and the ratio of the larger to the smaller exceeds $e^{.05}$. All other prefixes are unchanged. In particular,
\begin{equation}\label{strictleaf}
 J_A(p)-J_F(p)>.02(.04/l)^n
 \qquad(p_-\le p\le p_+),
\end{equation}
since the majority penalty at the selected prior is unchanged.

\paragraph{A polynomial lower bound.}
We can replace the single prefix by all prefixes with specified counts. Here are details, with deliberately conservative exponents. Put $t=lb$ and now reserve $r=\lceil70l\rceil$ readings of a most frequent type. Thus $70l\le r\le71l$ and at least $.49n$ readings of this type remain in the prefix, since $71l/n<.001$.

For each type with $m>0$ prefix readings, count positive increments (failures for $Y$, ones for $Z$). The log ratio is affine in the count, with step in $(2.57t,29t)$ for $Y$ and $(3.96b,4.02b)$ for $Z$. For the first interval use \eqref{atomwindow} and
$.15(1.99)/.116>2.57$, $1.38/.049+1.39/l<29$.
The real count giving zero log ratio lies between the two conditional mean counts: the expected log ratio is nonnegative under the numerator and nonpositive under the denominator by Jensen's inequality.

Round the other type's zero count to the nearest integer (omit absent types). This contributes at most $15t$ in absolute value. For the reserved type, adjust its prefix count to obtain the following total prefix log ratios:
\begin{itemize}
\item For $Y$ aim at $100t$ and round up, obtaining $[100t,130t]$. All original completions are positive since $1.39(71)<99$. Switch to signs. All zeros give a final log ratio below $-t$ since $1.98(70)>131$.
\item For $Z$ aim at $-160t$ and round up, obtaining $[-160t,-150t]$. All original completions are negative since $2.01(71)<150$. Switch to magnitudes. If the first 110 are failures, every completion has log ratio above $t$ since $110(2.57)-71(1.39)>161$.
\end{itemize}
Both targets are attainable before rounding: either extreme of the reserved type alone has absolute log ratio at least $.49n(.30b)>175t$. The adjusted count differs from its own real zero by at most $175/2.57+1<70$ for $Y$ or $175l/3.96+1<46l$ for $Z$.

Under either atom let $q$ be the one-step probability of a positive increment. The probability of count $j$ is at least
\[
 (m+1)^{-1}\exp\{- (j-mq)^2/[m q(1-q)]\}.
\]
Indeed $j$ is a mode at parameter $j/m$ by adjacent binomial ratios. Changing parameter to $q$ multiplies its mass by $\exp(-mD(j/m\Vert q))$, where $D$ is binary relative entropy. Apply $\log u\le u-1$ to each term, with endpoint cases by continuity.

For $Y,Z$ respectively, $q(1-q)>.048/l,.24$ and the two conditional probabilities differ by at most $1.38b,b$. For the adjusted type use $m\ge .49n$ and $lb<.01382$. The positive costs in the exponent are bounded respectively by
\[
 (1.38+70/490)^2 l/.048<49l,\qquad
 (1+46(13.82)/490)^2/.24<3l .
\]
For the other type the same ceilings apply: $(j-mq)^2/m$ is at most
$1.38^2+.00138+.25$ for $Y$ by expanding $(1.38mb+.5)^2/m$, or $1.5^2$ for $Z$. Hence the joint prefix event has mass greater than $n^{-54}$ under each atom, by independence and $m+1\le n$.

The switched event conditional on this prefix has probability at least $.49^{71l}$ or $(.04/l)^{110}$, each above $n^{-51}$ since $71\log(1/.49)<51$ and $51l-110\log(l/.04)$ is positive at $13.8$ and increasing thereafter. All switched leaves on that event favor the same new decision by a likelihood factor exceeding $e^t$. Summing their improvements yields
\[
 J_A(p)-J_F(p)>.49t n^{-105}>n^{-106}.
\]
The rational margins are checked in \texttt{poly.py}.

\paragraph{Transfer to prices.}
For $J_F(p_+)\le C\le J_F(p_-)$ the two optimal probabilities are the crossings in Section~\ref{strip}. Indeed both prices at the ends are strictly between the common values at $p_0$ and $p_1$. The fixed crossing belongs to $[p_-,p_+]$. At that probability $J_A(p_F)>C$ by \eqref{strictleaf}, hence $p_A>p_F$. Both regrets equal $Cp_i$ at their respective optima. The price interval has length greater than $.30(p_+-p_-)>.30(.34)(.013)/l>.0013/l$. For the quantitative bounds, evaluate the adaptive envelope at the fixed crossing. Its supporting slopes on this strip are between $-.4$ and $-.30$ by $M\le h(1)<.4$ and Section~\ref{strip}. Therefore
\[
 .30(p_A-p_F)\le J_A(p_F)-J_F(p_F)\le .4(p_A-p_F).
\]
The middle term exceeds $n^{-106}$ and is at most $B_{p_F}-J_F(p_F)<.012/n$.

\paragraph{Explicit prices.}
For $n=10^6$, use $13.8<l<13.82$. At $u=.85815$ and $v_*=.85835$ the maximizers of $f_p$ both lie in the specified $z$ interval, by evaluating $ps(z)$ at its ends. With $y_0=.9965$ and $z_0=.9975$, \eqref{unitder} gives
\[
 \begin{split}
 J_F(u)&\ge f_u(z_0)-.012/n>.20707443,\\
 J_F(v_*)&\le B_{v_*}\le f_{v_*}(y_0)+.001 f_{v_*}'(y_0)<.20700886 .
 \end{split}
\]
The second line uses concavity and the fact that the maximizer lies between $y_0$ and $z_0$. The script \texttt{block.py} checks the constants by rational arithmetic using the polynomial bounds of Section~\ref{simulation}. This proves the claimed inclusion.
\end{proof}

The witness in \eqref{strictleaf} is a positivity certificate. Its size does not estimate the typical gain of a policy or establish that the demand difference is practically detectable.

\paragraph{A concrete path check.}
For illustration take $n=10^6$, $x=.9968$ and $d=.9972$. These atoms illustrate the block mechanism; they are not asserted to maximize the fixed objective. Let $N_Y$ be the number of magnitudes in the original list. Reserve the last 1,000 readings as above, choosing magnitudes in a tie. The following prefixes have length 999,000. Counts refer only to the prefix. The final column is the prefix log ratio rounded down to six places.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$N_Y$ & Magnitude failures & Sign ones & Log ratio\\
\midrule
0&0&498247&$-4.996568$\\
250000&12593&0&$-4.964847$\\
499999&10372&0&$-4.978283$\\
500000&10429&0&$1.476925$\\
750000&8208&0&$1.464680$\\
1000000&5987&0&$1.452435$\\
\bottomrule
\end{tabular}
\end{center}
For the last row, every continuation in the original list predicts the positive atom. Switching to signs only on this prefix allows a negative decision after 1,000 zeros. For the first row the direction is reversed. The script \texttt{prefix.py} checks both the old and new signs using rational bounds. For a likelihood ratio $v>0$, put $t=(v-1)/(v+1)$ and sum $2t^j/j$ over odd $j$ through 21. The omitted absolute error is at most $2|t|^{23}/(23(1-t^2))$.

\paragraph{Interpretation.}
The decision maker can still use majority after purchase. The extra option improves the informed oracle at the fixed menu's worst prior. It raises the regret of buying too rarely relative to the immediate oracle branch, moving the optimal crossing to a larger purchase probability. There is no change to the price at which buying ceases, by Theorem~\ref{main}. Theorem~\ref{strictdemand} locates a strict interval but does not characterize every price at which the two curves separate.

\clearpage\appendix
\section{Reproducing the numerical inequalities}\label{replay}
The verification scripts and logs are packaged separately from the TeX submission. Run \texttt{sh checks/replay.sh} from the verification directory with Python 3.12, NumPy 2.3.5 and mpmath 1.3.0, with assertions enabled. Each script compares its output with an archived log through the runner. The numerical claims use directed enclosures and the indicated software arithmetic. This is a computer-assisted argument with no formal proof assistant.

\subsection*{Guide to the seven checks}
Paths start in \texttt{checks/}. In the tilted comparison $\kappa$ is the
multiplier and $\Gamma$ the shift. The decision variables $C,G$ retain
their price meanings throughout. The remaining time $T$ counts units of
$\Delta$, whereas $\Theta$ is the binary prediction target.

\medskip
{\small\raggedright
\begin{tabular}{@{}p{.225\linewidth}p{.30\linewidth}p{.39\linewidth}@{}}
\hline
Argument & Script or command & Scope of the check\\ \hline
Theorem~\ref{localgap} & \texttt{example.py} \newline{\footnotesize\texttt{gain}} & Exact worked example.\\[3pt]
Theorem~\ref{localgap} & \texttt{gap.py} \newline{\footnotesize\texttt{test}} & Backward induction for 1,212 short and 252 longer cases.\\[3pt]
Lemma~\ref{common}, \S\ref{left} & \texttt{left/verify.py} \newline{\footnotesize\texttt{exp, low, high}} & Constants and 24 intervals for the initial mass.\\[3pt]
\S\ref{kernel} & \texttt{central/discrete.py} \newline{\footnotesize\texttt{count, A}} & 47,958 walk checks and 600 clipped moments.\\[3pt]
\eqref{integral}, \eqref{bridge} & \texttt{bridge/run.py} \newline{\footnotesize\texttt{kernel.cert}} & Rebuilds 539 bounds using \texttt{bridge/kernel.py}.\\[3pt]
\S\ref{reverse} & \texttt{bridge/check.py} \newline{\footnotesize\texttt{bounds}} & Checks margins and the omitted tail.\\[3pt]
\eqref{times}, \eqref{target} & \texttt{central/audit.py 23} \newline{\footnotesize\texttt{moments, record}} & Crossing estimates over 145 cells including the unbounded last cell.\\
\hline
\end{tabular}\par}
\medskip
The example, backward induction and walk counts are regression tests.
The other four runs certify numerical steps in Theorem~\ref{main}.
The reduction to two atoms, the purchase argument and the general
proof of Theorem~\ref{localgap} are analytic.

\small\paragraph{Pointwise comparisons.}
In addition to the exact example, \texttt{gap.py} computes tree overlap by backward induction in the original experiment. At a state with $i$ signs, $j$ ones and $m$ successful magnitudes the terminal value is
$\min\{p^j(1-p)^{i-j}t^{2m},q^j(1-q)^{i-j}\}$.
At earlier states take the minimum of the magnitude-success successor and the sum of the two sign successors. Magnitude failure contributes zero. Comparing with all fixed counts tests both branches of Theorem~\ref{localgap}. These finite checks are separate from its proof.

\paragraph{Magnitude region.}
\texttt{left/verify.py} uses rational arithmetic, degree-100 exponential series with a geometric remainder, and the alternating arctangent series. It checks the constants for Lemma~\ref{common}, the 24 initial-mass intervals, and the strict gain comparison. The historical correction check is auxiliary.

\paragraph{Reverse walk.}
\texttt{bridge/run.py} and \texttt{kernel.py} generate 49 rows by 11 columns. Each row starts with $1000R$ followed by upper bounds multiplied by 1000 and rounded up. Start $\sqrt z$ at $.04$ and multiply by $1.007$, rounding up to six decimals and capping at 16. Count the first $.0016$ directly. For $0<r\le .25$ stop before the first cell with $z_1\ge a-1$ or at 256, checking that the omitted tail begins at or above $.93A_1$. Use $e^{-r_0 z_0}$ for the discount.
Integrate the normal variable over $[-7,7]$ with width $.025$ and right endpoints. Bound its scale by $\sqrt{z_0}$ for negative arguments of the normal variable and $\sqrt{z_1}+.000014$ for positive ones. Add $.4(.025)^3/24$ to each midpoint mass and $5\cdot10^{-12}$ for both tails. Round the argument of $G_\theta$ down in steps of $.002$, capped above at 28. Cap the resulting probability at one.
Integer enclosures start from
$(1-x/2^{36})^{2^{36}}\le e^{-x}\le(1+x/2^{36})^{-2^{36}}$.
To bound $g$ from below, round $L$ down, then find a multiple $y$ of $.001$ with $e^{-wy}\ge(1-e^{-L})/L$ using a lower bound on the left and an upper bound on the right. Use $y-.00202$ in the boundary. The convolution uses both exponential bounds according to coefficient signs. Its scale is $10^{24}$ before rounding up in units of $10^{-8}$. Normal masses use units of $10^{-9}$ and sum to less than two, so the nonnegative integer dot product is below $2\cdot10^{17}$. \texttt{bridge/check.py} verifies the rational margins and tail bounds.

\paragraph{Crossing.}
\texttt{central/audit.py 23} covers 145 cells, the last extending to infinity. It uses 35-digit interval arithmetic for scalar bounds. In the mesh, divide the exponential argument by 256, enclose the negative exponential by degrees seven and eight, then square eight times with directed integer rounding. For $Q_0$ substitute $z/\sqrt T$ and integrate the degree-24 upper polynomial in the exponent. On intervals of width $.005$ use the left endpoint for the decreasing integral and the right for the increasing exponential. \texttt{central/discrete.py} checks selected integer identities by path counting. These tests supplement the analytic kernel proof.
\paragraph{AI assistance.}
ChatGPT generated the English draft, mathematical arguments and verification code.
Replaying the scripts tests the recorded calculations and does not constitute independent review.

\paragraph{Additional reverse-walk checks.}
The supplementary program \texttt{reverse.py} enumerates the weighted
suffixes for $n=1,\ldots,12$. It separately counts the forward paths
that have crossed a line by time $k$, conditional on $S_k=i$.
Given this endpoint the forward history is uniform over its admissible
prefixes, so the count tests the reverse hit estimate directly.
The test uses five intercepts, three slopes and all feasible states up to
$k=120$. For a negative exponent $-t$ it compares the exact conditional
probability to a lower bound on $(1-t/2^{20})^{2^{20}}$ by repeated
squaring with downward rounding. These finite tests do not enter the proof.
\paragraph{Decision checks.}
The supplementary script \texttt{decision.py} compares full adaptive recursion with sign stopping in both experiments. It also solves the original four-atom reflected mixture by backward induction and tests the one-reading boundary estimate with rational arithmetic. The script \texttt{demand.py} tests local tangency at 48 prices and the single-reading formula at 34 prices. The script \texttt{global.py} checks constants and finite examples for Section~\ref{globalprice}. The tests supplement the analytic arguments.

\end{document}